\documentclass[aps,prl,reprint,amsmath,amssymb,nofootinbib]{revtex4-2}
\usepackage{amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Classical capacity of quantum channels is extensively superadditive},
pdfauthor={Jinzhao Wang},
pdfsubject={Classical communication over finite-dimensional quantum channels}}

\newcommand{\F}{\mathbb F}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\supp}{supp}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}

\begin{document}
\title{Classical capacity of quantum channels is extensively superadditive}
\author{Jinzhao Wang}
\email{wang.jinzhao226@gmail.com}
\affiliation{Zyphra, San Francisco, CA 94105, USA}
\begin{abstract}
We construct a deterministic family of pairs of finite-dimensional quantum
channels that apply random shifts and phase changes. Their joint classical
capacity exceeds the sum of their individual capacities by a gap that grows
linearly with both the input and the output qubit counts.
\end{abstract}
\maketitle

By coding separately over two parallel quantum channels \(\mathcal P\)
and \(\mathcal Q\), a sender and receiver can approach the sum of their
unassisted classical capacities, \(C(\mathcal P)+C(\mathcal Q)\) bits
per use of the pair, with vanishing decoding error. Can entangling the
inputs of the two channels increase this rate?

Each separate capacity already allows the sender to entangle inputs across
arbitrarily many uses of one channel and the receiver to measure its outputs
jointly. The Holevo--Schumacher--Westmoreland (HSW) theorem~\cite{holevo,hsw}
identifies the classical capacity of a channel \(\mathcal N\) with its
regularized Holevo information,
\begin{equation}
 C(\mathcal N)=\sup_{n\ge1}\frac{\chi(\mathcal N^{\otimes n})}{n},
 \label{l:hsw}
\end{equation}
where \(\chi\) denotes the Holevo information optimized over input ensembles.
Single-letter capacity formulas are known for several channel families, including
erasure, depolarizing, and entanglement-breaking channels~\cite{bennett-divincenzo-smolin,king-depolarizing,shor-entanglement-breaking,king-unital,king-hadamard,gaussian-optical,gaussian-optimizer}.
Recent work gives such formulas for qubit channels admitting a pure output~\cite{tang-damping}
and for generalized amplitude-damping channels~\cite{fang-damping,openai-damping}.
Kitamura proposes a Lean proof of strong Holevo additivity for all
qubit-to-qubit channels~\cite{kitamura-qubit}. Wu reports this result
and strong additivity for finite-dimensional phase-covariant
channels~\cite{wu-phase}.
In general, however, \(\chi\) is not additive, as Hastings
showed~\cite{hastings}, and recent finite-dimensional constructions
produce arbitrarily large additivity gaps~\cite{wang,cheng-lovitz-wu,shou-gorshkov}.

The longstanding question is whether joint coding can beat the sum of
the two \emph{regularized} Holevo quantities
(see, e.g.,~\cite[Sec.~1.3]{lovitz-wu}). Additivity of regularized minimum
output entropy fails in an infinite-dimensional commuting-operator
setting~\cite{collins-youn,kalantar-shobeiri,note-commuting}. For
finite-dimensional classical capacity, the question has remained open.

\begin{theorem}\label{thm:main}
Fix a prime \(p\) with \(\ln p\ge336\). For every sufficiently large even \(m\),
there is an explicit pair of channels \(\mathcal P,\mathcal Q\), each with
input dimension \(p^{m/2}\), such that
\begin{equation}
 \chi(\mathcal P\otimes\mathcal Q)-C(\mathcal P)-C(\mathcal Q)
 \ge \frac{m}{2p},
 \label{l:main}
\end{equation}
which implies \(C(\mathcal P\otimes\mathcal Q)\ge
C(\mathcal P)+C(\mathcal Q)+m/(2p)\).
\end{theorem}

In one joint use, a Bell measurement together with the two classical flags
yields at least \(C(\mathcal P)+C(\mathcal Q)+m/(2p)\) bits of
mutual information about a uniform Bell label. A codebook of Bell labels
achieves the same margin with a maximal-error guarantee.
Write \(C_{\max}^{(1),\varepsilon}(\mathcal N)\) for the largest number of
bits transmissible in one use with error at most \(\varepsilon\) on each
message~\cite[Def.~12.2]{klw-one-shot}.

\begin{corollary}[One-shot classical capacity]\label{cor:one-shot}
For the channel pairs of Theorem~\ref{thm:main},
\[
 C_{\max}^{(1),\varepsilon_m}(\mathcal P\otimes\mathcal Q)
 -C(\mathcal P)-C(\mathcal Q)
 \ge \frac{m}{2p},
\]
where \(\varepsilon_m\) vanishes exponentially as \(m\) grows at fixed \(p\).
\end{corollary}

Both channels apply random shifts and phase changes, called Weyl displacements.
A noise vector specifies how many times to apply each elementary displacement.
The \emph{mask channel} \(\mathcal P\) announces which noise coordinates it sets
to zero. The \emph{dilation channel} \(\mathcal Q\) announces the possible
values of each noise coordinate. In the joint code, the sender encodes the
message in a Bell pair and sends one half through each channel~\cite{werner-dense}.
A Bell measurement reads the message label shifted by the difference of the
two noise vectors. The announcements, or flags, tell the receiver which
shifts are possible.

Earlier random-unitary constructions draw unitaries from Haar
measure~\cite{hastings,fukuda-king-moser,collins-fukuda-nechita,collins-haagerup}.
Here we draw an alternating matrix \(J\) that specifies how the
displacements commute. All nonsingular \(J\) give the same Bell rate.
Could separate codes match it? From the mask-channel input we construct a
classical word and an auxiliary quantum register. For a typical nonsingular
\(J\) in large dimension, approaching the Bell rate would make tests of
linear functions of the word so reliable that the information they require
would exceed the register's entropy. To derandomize the construction, we put every
nonsingular form of a smaller size on the diagonal. We bound the rates
on the blocks that pass our tests even for inputs entangled across
them. The remaining blocks occupy too few coordinates to close the gap.

Because \(C(\mathcal N)\ge\chi(\mathcal N)\), the one-use advantage in
\eqref{l:main} simultaneously lower-bounds the classical capacity
gap \(C(\mathcal P\otimes\mathcal Q)-C(\mathcal P)-C(\mathcal Q)\) and
the Holevo gap \(\chi(\mathcal P\otimes\mathcal Q)-\chi(\mathcal P)-\chi(\mathcal Q)\).
By Weyl covariance, the Holevo gap also equals the additivity violation
of the minimum output von Neumann entropy~\cite{shor,holevo-covariance}.

Theorem~\ref{thm:catalogue} in the Supplemental Material (SM)~\cite{sm}
proves \eqref{l:main} for the deterministic construction whenever \(m\)
is even and at least the square of the catalogue length at block width
\(b_*=p^2+1\). This sufficient threshold grows as \(p^{(1+o(1))p^4}\)
with \(p\). A sharper sufficient threshold is given in the SM.
Smaller even \(m\) may also work.
The joint input has dimension \(p^m\), or \(m\log p\) qubits, with \(\log\)
to base two. This qubit count also bounds the joint capacity by data
processing. The quantum output has the same dimension. Counting the
\(2^m\) masks and \((p-1)^m\) multiplier flags brings the full output to
\(m\log[2p(p-1)]\) qubits. All three additivity gaps therefore
\emph{scale linearly} with both the input and the output qubit counts.

We describe the channels and their Bell readout, then use output purity
to bound the separate rates. The contradiction sharpens the bound for the
mask channel.

\textit{Channel constructions.}---Let \(p\) be an odd prime and \(m\) a
positive even integer. Each
channel input consists of \(m/2\) systems of \(p\) levels, giving
Hilbert-space dimension \(d\coloneqq p^{m/2}\). On a single \(p\)-level
system, the shift operator \(X_p\) maps
\(|j\rangle\mapsto|j+1\bmod p\rangle\) and the phase operator \(Z_p\)
maps \(|j\rangle\mapsto e^{2\pi i j/p}|j\rangle\), obeying
\(Z_pX_p=e^{2\pi i/p}X_pZ_p\).

A noise vector is an element of \(\F_p^m\), an \(m\)-tuple over the
field \(\F_p\) of integers modulo \(p\). To specify how their displacements
commute, fix a nonsingular alternating matrix \(J\), with
\(J(v,w)\coloneqq v^{\mathsf T}Jw\), \(J(v,v)=0\) for all \(v\), and
\(Jv=0\) only for \(v=0\). Choose a \emph{symplectic basis} of \(m/2\)
shift--phase pairs, one per system, each ordered (shift, phase). In this basis the matrix of \(J\) is
\(\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)^{\oplus m/2}\).
Each block pairs the phase with the shift to give \(1\), and the reverse order gives \(-1\).
Zeros between blocks mean that displacements on different systems
commute. For coordinates \((s_i,t_i)\) in pair \(i\), the Weyl displacement
is a product of shifts and phases~\cite{note-css}.
\[
 W_v\ \propto\ X_p^{s_1}Z_p^{t_1}\otimes\cdots\otimes
                   X_p^{s_{m/2}}Z_p^{t_{m/2}} .
\]
The overall phase cancels in
\(W_v\rho W_v^\dagger\). We choose it so that \(W_{-v}=W_v^\dagger\).
Changing the symplectic basis gives a unitarily equivalent pair:
a change of Weyl representation acts by a unitary on \(\mathcal P\)
and its complex conjugate on \(\mathcal Q\).

We sample the noise in the original coordinates. We want a noise entry
\(y_i\) to contribute a phase determined by the matching Weyl coordinate
\(w_i\). This requires \(J(v,w)=y\cdot w\) for every \(w\). Since \(J\)
is nonsingular, the unique solution is \(v=(J^{\mathsf T})^{-1}y\).
The channel therefore applies \(V_y\coloneqq W_v\), and commuting it
past \(W_w\) gives the phase \(e^{2\pi i(y\cdot w)/p}\).
Averaging along the \(i\)th coordinate axis \(e_i\) gives
\[
 \frac1p\sum_{r=0}^{p-1} V_{r e_i} W_w V_{r e_i}^{\dagger}
 =\left(\frac1p\sum_{r=0}^{p-1}e^{2\pi i r w_i/p}\right)W_w .
\]
For \(w_i=0\) every phase is one. Otherwise \(r w_i\) runs through
\(\F_p\), and the \(p\)th roots of unity sum to zero. Thus only Weyl
components with \(w_i=0\) survive, even if the displacement acts on
several systems.

To define the two flagged channels, set \(k\coloneqq\lfloor\sqrt p\rfloor\)
and choose the mask retention probability
\(\lambda\coloneqq(p-k)/(p+k^2-2k)\).
\begin{itemize}
\item \emph{Mask channel \(\mathcal P\):} Form a random mask
\(T\subseteq\{1,\ldots,m\}\) by retaining each coordinate independently
with probability \(\lambda\). Conditioned on \(T\), draw \(y\in\F_p^m\)
uniformly among vectors supported outside \(T\) (i.e., \(y_i=0\) for
\(i\in T\)), apply \(V_y\), and output \(T\) as a classical flag. Its
conditional quantum action is the projection
\[
 E_T(\rho)\coloneqq \mathbb E_{y\mid T}\,V_y\rho V_y^{\dagger}.
\]
\item \emph{Dilation channel \(\mathcal Q\):} Draw a flag vector
\(A=(A_1,\ldots,A_m)\) of independent uniform nonzero multipliers in
\(\F_p\setminus\{0\}\). Conditioned on \(A\), draw each noise entry
\(z_i\) independently and uniformly from the dilated interval
\(\{0,A_i,\ldots,(k-1)A_i\}\), apply the entrywise complex-conjugate
displacement \(V_z^*\) (in a fixed input basis), and report \(A\).
\end{itemize}
Writing both channels together with their classical flags,
\begin{align}
 \mathcal P(\rho)&\coloneqq \mathbb E_T\bigl[|T\rangle\langle T|\otimes E_T(\rho)\bigr],\nonumber\\
 \mathcal Q(\rho)&\coloneqq \mathbb E_{A,z}\bigl[|A\rangle\langle A|\otimes
       V_z^{*}\rho\,(V_z^{*})^{\dagger}\bigr].
 \label{l:channels}
\end{align}
Both sender and receiver know \(J\), which enters only through the Kraus
operators \(\sqrt{\Pr(T,y)}\,|T\rangle\otimes V_y\) and
\(\sqrt{\Pr(A,z)}\,|A\rangle\otimes V_z^*\). Each channel use draws
fresh flags and noise independently.

\textit{Bell encoding.}---In the conjugation basis, let
\(\Phi\coloneqq d^{-1/2}\sum_{j=0}^{d-1}|j\rangle|j\rangle\) be the
maximally entangled state of two inputs. To send a uniform message
\(a\in\F_p^m\), the sender prepares the Bell codeword
\((V_a\otimes \mathrm{Id})\Phi\) and transmits one half through
\(\mathcal P\) and the other through \(\mathcal Q\). By Weyl trace
orthogonality, these \(p^m=d^2\) states form an orthonormal basis.
Using the transpose-conjugation identity
\((\mathrm{Id}\otimes V_z^{*})\Phi=(V_z^{\dagger}\otimes \mathrm{Id})\Phi\)
(also central to conjugate-channel
constructions~\cite{hayden-winter}), the displacement from \(\mathcal Q\)
transfers to the first register. The combined operator
\(V_yV_aV_z^\dagger\) equals \(V_{a+y-z}\) up to an unobservable phase,
so a Bell measurement on the outputs recovers the classical label
\begin{equation}
 a+y-z .
 \label{l:bell-label}
\end{equation}

For example, take \(p=5,m=4\), so each channel acts on two five-level
systems and \(k=2\). Suppose the receiver sees flags \(T=\{1,3\}\) and
\(A=(1,1,2,1)\). On the retained coordinates the errors are uniform on
\(\{0,-1\}\) and \(\{0,-2\}\), respectively. On each of the other two
coordinates the error is uniform on \(\F_5\). These independent choices give
\(2\cdot5\cdot2\cdot5=100\) equally likely errors. Subtracting each from the
observed Bell label leaves 100 equally likely messages out of \(5^4=625\).
For these flags the receiver thus learns \(\log(625/100)\simeq2.64\) bits.
If the sender uses only the five labels \((u,u,u,u)\), the same Bell
outcome and flags identify the message uniquely. Two compatible values of \(u\) would have to differ
by \(\pm1\) on the first coordinate and by \(\pm2\) on the third.

For any nonsingular \(J\), the \(k\) equally likely errors per retained
coordinate and \(p\) per omitted coordinate give \(|T|\log(p/k)\) bits
by the same count. Averaging over the flags gives the mutual information
between the uniform message and the full readout,
\begin{equation}
 I_{\rm Bell}=m\lambda\log(p/k)\quad\text{bits per joint use},
 \label{l:bell-rate}
\end{equation}
which lower-bounds \(\chi(\mathcal P\otimes\mathcal Q)\)
(SM, Proposition~\ref{prop:bell}).

\textit{Individual capacity bounds.}---The Bell rate is the same for every
nonsingular \(J\), so we can choose \(J\) to limit the separate capacities.
To prove suitable choices exist, fix a prime \(p\) with \(\ln p\ge336\) and draw the
entries above the diagonal independently and uniformly in \(\F_p\).

Across \(n\) uses, let \(W_x\) be the tensor product of Weyl operators with
label \(x\in\F_p^{mn}\), and let \(\wt x\) count its nonzero entries.
For the dilation channel, a nonzero entry \(x_i\) contributes the Fourier
factor \(k^{-1}\sum_{j=0}^{k-1}e^{2\pi i x_i A_i j/p}\) up to conjugation.
Its mean squared magnitude over the nonzero multiplier \(A_i\) is
\(\alpha\coloneqq(p-k)/[k(p-1)]\). Independence across coordinates gives
weight \(\alpha^{\wt x}\). We seek a form \(J\) for which every input \(\rho\)
and blocklength \(n\) satisfy
\begin{equation}
 \sum_x \alpha^{\wt x}|\Tr(\rho W_x)|^2
 \le e^{n m^{7/8}}\bigl[1+(p-1)\alpha^2\bigr]^{mn/2}.
 \label{l:moment}
\end{equation}

One operator controls every \(n\). Set
\(B_\alpha\coloneqq\sum_{v\in\F_p^m}\alpha^{\wt v}W_v\otimes W_{-v}\).
Reordering factors writes the left side of \eqref{l:moment} as
\(\Tr[(\rho\otimes\rho)B_\alpha^{\otimes n}]\le\|B_\alpha\|^n\).
In the trace-moment expansion the phases are linear in the random entries
of \(J\). Averaging cancels the nonconstant phases. Counting the remaining
terms shows that the probability of drawing a nonsingular \(J\) with
\(\|B_\alpha\|>e^{m^{7/8}}[1+(p-1)\alpha^2]^{m/2}\) tends to zero
(SM, Lemma~\ref{lem:radial}).

The same moment bounds both output purities. For \(\mathcal Q^{\otimes n}\),
the left side of \eqref{l:moment} at \(\rho^*\) is \(d^n\) times the expected
purity of the quantum output given the flags. For \(\mathcal P^{\otimes n}\),
a Weyl coefficient survives precisely when the mask contains its support.
Sampling the mask at density \(\alpha\) therefore gives the same weight
\(\alpha^{\wt x}\). Reweighting to the channel density \(\lambda\) and
using \(S(\sigma)\ge-\log\Tr(\sigma^2)\) gives the bounds
\[
 \frac{C(\mathcal Q)}m\le R_{\mathcal Q}+2m^{-1/8},\qquad
 \frac{C(\mathcal P)}m\le R_{\mathcal P}+2m^{-1/8},
\]
where \(R_{\mathcal Q}\coloneqq\tfrac12\log[1+(p-1)\alpha^2]\) and
\(R_{\mathcal P}\coloneqq\lambda\log(p/k)-R_{\mathcal Q}\)
(SM, Proposition~\ref{prop:separate}). The sum of the upper bounds exceeds the Bell rate
per coordinate by \(4m^{-1/8}\). Even optimizing the scalar tilt in this
norm estimate cannot put the sum below the Bell rate (SM, Sec.~\ref{sec:sharp}).
To obtain a gap we show that \(C(\mathcal P)/m\) falls strictly below \(R_{\mathcal P}\).

\textit{A strict bound by contradiction.}---To rule out saturation, we use a
nonsingular alternating form \(J\) with three properties. We call such a form
\emph{admissible}.
\par\noindent (i) The Weyl moment bound \eqref{l:moment} holds for every input at every blocklength.
\par\noindent (ii) For a one-use mask of density \(\lambda\), the expected
nullity of the restriction of \(J\) to the mask is at most \(\sqrt m\).
This bounds the mean number of coordinates needed to make the restriction nonsingular.
\par\noindent (iii) For each eligible residual commutation matrix, assign a
probability distribution to the answers on each row. Only a bounded number
of words can have a large product of these probabilities across the rows,
for any choice of the distributions (SM, Lemma~\ref{lem:list}).

For fixed \(p\) with \(\ln p\ge336\) and even \(m\ge p^{16}\), a uniformly sampled
alternating \(J\) is admissible with probability at least
\(1-p/(p^2-1)-3/m\) (SM, Theorem~\ref{thm:quant}).

If separate codes could approach the Bell rate per coordinate as \(m\) grows,
the dilation bound would force the mask channel to approach \(R_{\mathcal P}\)
bits per coordinate. Its blocklength \(n=n(m)\) may be any positive integer.

\emph{Entropy gained by restoring one coordinate.}\enspace
For an \(n\)-use input \(\rho\) and a fixed mask \(T\), the entropy deficit \(n\log d-S(E_T\rho)\)
measures how far the output entropy lies below its maximum. To see what
one more retained coordinate contributes, vary the retention probability
\(\mu\) and write \(h(\mu)\coloneqq(mn)^{-1}\mathbb E_T[n\log d-S(E_T\rho)]\)
for the mean deficit per coordinate.
The Weyl orbit of \(\rho\) has equal output entropies and a maximally mixed
mean quantum output at each mask. Thus maximizing \(mn\,h(\lambda)\) gives
\(\chi(\mathcal P^{\otimes n})\). Our assumption is \(h(\lambda)\to R_{\mathcal P}\)
along a sequence of admissible forms and inputs. Reweighting
\eqref{l:moment} gives
\begin{equation}
 \begin{aligned}
 h(\mu)&\le R_{\mathcal P}+(\mu-\lambda)\log(p/k)+2m^{-1/8}\\
     &\quad+\mu\log\frac{\mu}{\lambda}
          +(1-\mu)\log\frac{1-\mu}{1-\lambda}.
 \end{aligned}
 \label{l:contact}
\end{equation}
Restoring coordinate \(i\) raises the deficit by
\(D(E_{T\cup\{i\}}\rho\Vert E_T\rho)\). Erasing other coordinates decreases
this gain by data processing~\cite{lindblad}, so the mean gain \(h'(\mu)\)
is nondecreasing in the mask density. At saturation \(h(\lambda)\)
approaches its upper bound in \eqref{l:contact}. Just to the left of
\(\lambda\), that bound falls at slope \(\log(p/k)\) up to a quadratic
correction. Convexity then forces \(h'(\lambda)\ge\log(p/k)-o(1)\)
(SM, Lemma~\ref{lem:secant}).

\emph{How much information the register can hold.}\enspace
We first isolate the part of the mask output that can depend on the input.
Enlarge the retained mask in each block until the restricted form is
nonsingular. This adds at most \(n\sqrt m\) coordinates on average across
the \(n\) blocks. The Weyl operators surviving on the enlarged mask
\(T^\sharp\), the \emph{core}, now act on one tensor factor. The state on
that factor is \(\beta\), and the complementary factor of dimension
\(d_{\rm res}\) is maximally mixed. Thus the core output is
\(\beta\otimes\mathrm{Id}/d_{\rm res}\). Near saturation the retained state \(\beta\) obeys
\(\limsup_m 2\mathbb E S(\beta)/(mn)<1.022\) (SM, Sec.~\ref{sec:saturation}).

Now restore each coordinate outside the core with probability
\(t\coloneqq15/\ln p\). Expand the square root of this enlarged output
in residual Weyl operators. The squared Hilbert--Schmidt norms of the coefficients,
normalized to sum to one, give a distribution on words \(X\) indexed by
the restored coordinates. Each coefficient, regarded as a vector and
normalized, encodes its word in a pure state of an auxiliary register \(Z\)
on two copies of the retained space. The average state has marginals
\(\beta\) and \(\beta^*\), so \(I(X:Z)\le 2S(\beta)\) at each mask.
The increase in entropy deficit from these restorations lower-bounds
\(H(X)\). The slope bound therefore gives
\(\liminf_m\mathbb E H(X)/(mn)\ge t(1-\lambda)\log(p/k)>5.40\)
(SM, Lemmas~\ref{lem:enlarged-mask} and \ref{lem:record-entropy}).

\emph{How much information the tests require.}\enspace
For an omitted coordinate, compare the outputs before and after restoring
it. Near saturation, the square-root measurement estimate (SM, Lemma~\ref{lem:core-gain})
and the slope bound show that the ratio of paired eigenvalues
(restored over original) concentrates near \(p/k\) under the joint law
of the mask, omitted coordinate and spectral pair. Matching the shifted
log-eigenvalues in bins gives a
binary test that accepts the restored state with probability tending to
one on average. A state invariant under the core average passes with
probability at most \(k/p\) when the tested coordinate is outside the core
(SM, Lemma~\ref{lem:local-test}).

Each still-omitted coordinate \(i\) gives a linear query about \(X\).
Commuting its residual Weyl operator past that of \(X\) produces the
phase \(e^{2\pi i s/p}\), where \(s\) is the corresponding row of the
residual commutation matrix applied to \(X\). Conjugation thus shifts
the query Weyl operator's eigenspace label by \(s\). Translating the
local test by this shift gives effects \(\Pi_{i,s}\)
on \(Z\) that test each proposed answer \(s\) and satisfy
\begin{equation}
 \sum_{s\in\F_p}\Pi_{i,s}\le k\,\mathrm{Id}.
 \label{l:tests}
\end{equation}
Averaged over all queried sites, the rejection probability for the true answer is at most
\(1-2^{-6t}+o(1)\)
(SM, Proposition~\ref{prop:shift-tests}). For a row with mean rejection
\(\varepsilon_i\), binary data processing and \eqref{l:tests} bound the
conditional answer entropy given \(Z\) by
\(\log k+1+\varepsilon_i\log(p/k)\).

Why should a fresh query still carry information? Consider first a word drawn
uniformly from \(K\) possibilities. After \(j\) queries, their answers divide
the words into at most \(p^j\) classes. By (iii), each class contains at most
\(N_p\) words for which the product of the conditional answer probabilities is large.
A small product means that the negative log-probability of the answer
is large on average over the rows. Averaging this quantity over all words
gives the entropy of the next answer given the row and the earlier answers.
As long as \(p^jN_p/K\le1/p\), the words outside the exceptional sets
alone contribute at least \(0.927\log p\) bits to that entropy. Comparing
with the entropy given \(Z\), the register must account for at least
\(0.424\log p\) bits per row before the loss from rejected answers.
An arbitrary word distribution is a mixture of uniform ones
(SM, Lemma~\ref{lem:row-queries}).

Summing over rows and blocks and subtracting the cost of rejections gives
a lower bound of \(0.424\,\mathbb E H(X)/(mn)-0.985-o(1)\) bits per
coordinate (SM, Sec.~\ref{sec:finish}). Since the limiting lower bound
on the word entropy exceeds \(5.40\) bits per coordinate, the same register would satisfy
\begin{equation}
 \begin{aligned}
 \limsup_m\frac{\mathbb E I(X:Z)}{mn}&<1.022,\\
 \liminf_m\frac{\mathbb E I(X:Z)}{mn}&>1.30.
 \end{aligned}
 \label{l:contradiction}
\end{equation}
These estimates concern the same ensemble averaged over the same masks,
and hold for any choice of \(n(m)\).

\textit{From contradiction to a fixed channel pair.}---If there were
no uniform shortfall below \(R_{\mathcal P}\), we could choose a sequence
of admissible forms, blocklengths and inputs with \(h(\lambda)\to R_{\mathcal P}\)
by \eqref{l:contact}. Equation~\eqref{l:contradiction} rules this out.
The finite estimates following SM Lemma~\ref{lem:heterogeneous} give
\(h(\lambda)\le R_{\mathcal P}-\delta_p\) with \(\delta_p=1/(2p)\)
for every admissible form, input, and blocklength at even \(m\ge p^{16}\).
At these sizes \(2m^{-1/8}\le\delta_p/2\), so the
separate bounds give, for all \(r,s\ge1\),
{\small\begin{equation}
 \frac{\chi(\mathcal P^{\otimes r})}{r}
 +\frac{\chi(\mathcal Q^{\otimes s})}{s}
 +\frac{m\delta_p}{2}
 \le m\lambda\log\frac{p}{k}
 \le\chi(\mathcal P\otimes\mathcal Q).
 \label{l:fixed}
\end{equation}}
Taking the two suprema independently gives a gap of at least \(m/(4p)\) for each such admissible form.

For a deterministic choice, repeat the list of all nonsingular forms of
a smaller even size \(b\) along the diagonal and fill the remainder with
two-dimensional blocks. Every block has the same Bell rate per coordinate.
For \(b\ge p^2+1\), a higher Weyl moment and a sharper estimate for
the translated tests give a mask-channel shortfall that exceeds the
finite-size errors, even for inputs entangled across the passing blocks
(SM, Lemma~\ref{lem:heterogeneous}).
Failing blocks and padding occupy at most \(8/\sqrt b+1/\sqrt m\le9/\sqrt b\) of the
coordinates. In either channel, adding their outputs can increase the
information by at most twice their input qubit count. For the choice of
\(b\) in SM Sec.~\ref{sec:catalogue}, the Bell rate therefore exceeds
the sum of the separate capacities by at least \(m/(2p)\) bits.
SM Sec.~\ref{sec:one-shot} gives the code for Corollary~\ref{cor:one-shot}.
The Lean formalization verifies the \(m/(2p)\) gap and the one-shot bound for every
prime with \(\ln p\ge336\) and every even \(m\) in the range of
SM Theorem~\ref{thm:catalogue}~\cite{lean-certificate}.

\paragraph{AI use disclosure.}
This result grew out of an effort to extend earlier work on Holevo additivity~\cite{wang}
to an additivity gap that grows linearly with the number of input qubits.
The author used GPT-6.2 Astra to develop the channel construction and its
proof and prepare the manuscript.
The author takes full responsibility for
the manuscript and its results.

\paragraph{Data availability.}
The Lean formalization is available on GitHub~\cite{lean-certificate}.

% SM begins on a fresh page in one-column format.
\clearpage
\onecolumngrid
\allowdisplaybreaks[2]
\setcounter{secnumdepth}{2}
\setcounter{section}{0}
\setcounter{equation}{0}
\setcounter{theorem}{0}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\thesubsection}{\thesection.\arabic{subsection}}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\thetheorem}{S\arabic{theorem}}
\makeatletter
\renewcommand{\p@subsection}{}
\makeatother
% Distinct anchors also when a counter restarts in the supplement.
\renewcommand{\theHsection}{supp.\thesection}
\renewcommand{\theHsubsection}{\theHsection.\arabic{subsection}}
\renewcommand{\theHequation}{supp.\theequation}
\renewcommand{\theHtheorem}{supp.\thetheorem}
\phantomsection\label{supplement}
\begin{center}
{\large\bfseries Supplemental Material\par}
\smallskip
{\large\bfseries Classical capacity of quantum channels is extensively superadditive\par}
\end{center}

We prove Theorem~\ref{thm:main} and Corollary~\ref{cor:one-shot} of the Letter.
Section~\ref{sec:construction} computes the Bell rate and bounds the separate
rates by output purity. Section~\ref{sec:strict} proves a strict shortfall
for the mask channel at every blocklength (Theorem~\ref{thm:quant}).
Section~\ref{sec:sharp} shows where the purity estimate is sharp and gives a two-use code.
Section~\ref{sec:catalogue} proves the explicit gap for the deterministic
family (Theorem~\ref{thm:catalogue}) and constructs its one-shot code.

\section{Channels and rate bounds}\label{sec:construction}

\subsection{Notation}\label{sec:prelim}

All rates and entropies are in bits. We write \(\log\) for the base-two logarithm,
\(\ln\) for the natural logarithm, \(S\) for von Neumann entropy, \(H\) for
Shannon entropy and \(I\) for mutual information. For states \(\rho,\sigma\),
\(D(\rho\Vert\sigma)\coloneqq\Tr[\rho(\log\rho-\log\sigma)]\) if
\(\supp\rho\subseteq\supp\sigma\), and \(+\infty\) otherwise.
Inverses and logarithms of states act on their supports.

We use \(X^\dagger\) for the adjoint, \(X^*\) for entrywise conjugation in the
computational basis, and \(\|X\|_2^2\coloneqq\Tr(X^\dagger X)\).
Write \([j]\coloneqq\{1,\ldots,j\}\). In \(O_p\) and \(o_p\), the prime
\(p\) is fixed, \(m\) grows through even integers, and the blocklength
\(n\) may depend arbitrarily on \(m\).

\subsection{Channel definitions and Bell encoding}\label{sec:channels}

\paragraph{Parameters and mask density.}
Fix a prime \(p\) with \(\ln p\ge336\), and take \(k=\lfloor\sqrt p\rfloor\) and
\(\lambda=(p-k)/(p+k^2-2k)\) as in the Letter. This choice of \(\lambda\)
makes the separate rate bounds sum to the Bell rate up to finite-size errors
(Section~\ref{sec:converse}). Since \(\sqrt p-1\le k\le\sqrt p\),
\[
 0\le\lambda-\tfrac12=\frac{p-k^2}{2(p+k^2-2k)}
 \le\frac{\sqrt p}{p-1}<0.0001 .
\]

\paragraph{Weyl commutation relations.}
Use the original coordinate basis of \(\F_p^m\) for sampling noise,
and write \(\F_p^T\) for the vectors supported on \(T\subseteq[m]\).
For a nonsingular alternating form \(J\), use shift and phase exponents
\(v_{\rm sh},v_{\rm ph}\) in the symplectic basis of the Letter. Set
\(e_p(a)\coloneqq e^{2\pi i a/p}\). On the computational basis
\(j\in\F_p^{m/2}\), choose the Weyl phases by
\[
 W_v|j\rangle\coloneqq e_p\bigl(v_{\rm ph}\cdot(j+v_{\rm sh}/2)\bigr)
 |j+v_{\rm sh}\rangle .
\]
Then \(W_vW_w=e_p(J(v,w)/2)W_{v+w}\), \(W_v^\dagger=W_{-v}\) and
\(\Tr W_v=d\mathbf1_{v=0}\), where \(d=p^{m/2}\).
For \(V_y=W_{(J^{\mathsf T})^{-1}y}\), the pairing with \(w\) is \(y\cdot w\).
Hence \(V_yW_w V_y^\dagger=e_p(y\cdot w)W_w\).

\begin{definition}[Flagged Weyl channels]\label{def:channels}
Both channels sample fresh noise independently on each use and append a
\emph{classical flag} (an orthogonal output register) announcing the sampled
noise distribution.
\begin{itemize}
\item \emph{Mask channel \(\mathcal P\):} Sample a mask \(T\subseteq[m]\) by
including each coordinate independently with probability \(\lambda\). Conditioned
on \(T\), draw \(y\) uniformly from \(\F_p^{T^c}\), apply \(V_y\), and output
\(T\) as the classical flag.
\item \emph{Dilation channel \(\mathcal Q\):} Fix the interval
\(I_k\coloneqq\{0,\ldots,k-1\}\subset\F_p\). Independently for each
coordinate \(i\in[m]\), draw a nonzero multiplier \(A_i\) uniformly from
\(\F_p^\times\coloneqq\F_p\setminus\{0\}\) and then draw \(z_i\) uniformly from
\(A_iI_k\). Apply the entrywise complex-conjugate displacement \(V_z^*\)
(in the fixed computational basis) and output \(A\coloneqq(A_1,\ldots,A_m)\) as
the classical flag.
\end{itemize}
\end{definition}

The channels act as in \eqref{l:channels}. At mask \(T\), the conditional
average \(E_T\) retains \(W_w\) exactly when \(\supp w\subseteq T\), by
orthogonality of the phases \(e_p(y\cdot w)\). It is the trace-preserving
conditional expectation onto \(\mathcal A_T\coloneqq\operatorname{span}
\{W_w:w\in\F_p^T\}\). Thus \(E_T E_{T'}=E_{T\cap T'}\), and \(E_T\) commutes
with left and right multiplication by elements of \(\mathcal A_T\).

\begin{proposition}[Bell ensemble]\label{prop:bell}
For every nonsingular alternating form \(J\), each retained coordinate of the
one-use Bell readout carries \(\log(p/k)\) bits about a uniform message given the
flags. Averaging over the mask yields
\begin{equation}\label{eq:bell}
 \chi(\mathcal P\otimes\mathcal Q)\ge m\lambda\log(p/k).
\end{equation}
\end{proposition}
\begin{proof}
The Bell vectors form an orthonormal basis by Weyl trace orthogonality.
Moving \(V_z^*\) to the first register as \(V_z^\dagger\) sends the input
label \(a\) to \(a+y-z\). Given \(T,A\), the noise \(y-z\) is uniform on
\(-A_iI_k\) for \(i\in T\) and on \(\F_p\) elsewhere, independently
across sites. Its support therefore occupies a fraction \((k/p)^{|T|}\)
of the label space. A uniform message gives a uniform output label, so
the mutual information given the flags is \(|T|\log(p/k)\).
The outputs are diagonal in this flagged Bell basis. Their Holevo
information for the ensemble is thus \(\mathbb E|T|\log(p/k)=m\lambda\log(p/k)\).

\end{proof}

\subsection{Uniform Weyl moment bound}\label{sec:moment}

The natural weight for the dilation channel is
\(\alpha\coloneqq(p-k)/[k(p-1)]\), with \((p-1)\alpha^2<1.03\) since
\(k\ge0.999\sqrt p\). Across \(n\) uses of a block of \(m\) coordinates,
the form is \(J^{\oplus n}\) and the input dimension is \(d^n=p^{mn/2}\).
For \(v=(v^{(1)},\ldots,v^{(n)})\in\F_p^{mn}\), set
\(W_v=\bigotimes_j W_{v^{(j)}}\) and let \(\wt v\) count its nonzero entries.
We use \(\mathcal A_T,E_T\) for masks \(T\subseteq[mn]\) as before.
A uniform alternating matrix has independent uniform entries above the diagonal.

\begin{lemma}[Weyl moment at the channel weight]\label{lem:radial}
Fix \(p\). With probability tending to \(1\) as even \(m\to\infty\), a uniform
alternating \(m\times m\) matrix \(J\) over \(\F_p\) is either singular or
satisfies
\begin{equation}\label{eq:radial}
 \sum_{v\in\F_p^{mn}} \alpha^{\wt v}|\Tr(\rho W_v)|^2
 \le e^{n m^{7/8}}\bigl(1+(p-1)\alpha^2\bigr)^{mn/2}
\end{equation}
for every blocklength \(n\ge1\) and every \(n\)-use density operator \(\rho\).
More generally, put \(B_\alpha=\sum_v\alpha^{\wt v}W_v\otimes W_{-v}\) for a
nonsingular \(J\). For every \(\tau_{\rm tail}>0\) and integer \(\kappa\ge1\),
\begin{equation}\label{eq:moment-tail}
 \Pr\!\left\{J\text{ nonsingular},\
 \|B_\alpha\|>\tau_{\rm tail}[1+(p-1)\alpha^2]^{m/2}\right\}
 \le p^{m+4\kappa^2}\tau_{\rm tail}^{-2\kappa}.
\end{equation}
\end{lemma}
\begin{proof}
For nonsingular \(J\), reordering the tensor factors makes the left side of \eqref{eq:radial}
\(\Tr[(\rho\otimes\rho)B_\alpha^{\otimes n}]\le\|B_\alpha\|^n\).
It suffices to bound this one operator norm.

For an integer \(\kappa\ge1\), expand \(B_\alpha^\kappa\) in the doubled Weyls \(W_v\otimes W_{-v}\).
The coefficient at \(v\) is the sum over \(\kappa\)-tuples with
\(\sum_i x_i=v\) of
\(\alpha^{\sum_i\wt x_i}e_p(\sum_{i<j}J(x_i,x_j))\).
These coefficients are defined even for singular \(J\).
Let \(T_J\) be the sum of their squared magnitudes. For nonsingular \(J\),
Weyl orthogonality gives \(\|B_\alpha\|^{2\kappa}\le\Tr B_\alpha^{2\kappa}
=p^m T_J\), and \(T_J\ge0\) for every \(J\).

Expanding the squares pairs tuples with equal sum. Concatenate the first tuple
with the second negated and reversed. The resulting \(2\kappa\) columns
sum to zero and their phase is \(e_p(\sum_{i<j}J(x_i,x_j))\), since
the cross term is \(J(v,-v)=0\).

The coefficient of each independent entry of \(J\) is
\(\Lambda(a,c)\coloneqq\sum_{i<j}(a_i c_j-c_i a_j)\) for the corresponding
two rows \(a,c\). Averaging over \(J\) therefore leaves precisely the matrices
whose row space \(\mathcal V\) is isotropic for \(\Lambda\). Every row has sum zero.

The weight of a surviving matrix factors over its rows. We will find
two disjoint sets of coordinates, either of which determines a row in
\(\mathcal V\). Cauchy--Schwarz will then bound the sum of the row weights.
Let \(G\) generate \(\mathcal V\) with \(r\) independent rows, and add the
all-ones matrix to the matrix of \(\Lambda\) to obtain \(\Lambda_+\). Isotropy and the
zero row sums give \(G\Lambda_+G^{\mathsf T}=0\). Since \(\Lambda_+\) is upper triangular with
diagonal entries one, the first \(j\) columns of \(G\) and \(G\Lambda_+\) have the
same span for every \(j\). The pivot columns \(\mathcal S_1\) therefore form a
basis in both. Thus
\((G\Lambda_+)_{\mathcal S_1^c}G_{\mathcal S_1^c}^{\mathsf T}
=-(G\Lambda_+)_{\mathcal S_1}G_{\mathcal S_1}^{\mathsf T}\)
has rank \(r\). The remaining columns of \(G\) contain a second basis
\(\mathcal S_2\), so \(r\le\kappa\).
Projection onto either basis is a bijection onto \(\F_p^r\). Since \(\alpha<1\),
Cauchy--Schwarz bounds the weight sum for one row by
\[
 \sum_{a\in\mathcal V}\alpha^{\wt a}
 \le\prod_{j=1}^2
   \left(\sum_{a\in\mathcal V}\alpha^{2\wt(a|_{\mathcal S_j})}\right)^{1/2}
 =[1+(p-1)\alpha^2]^r\le[1+(p-1)\alpha^2]^\kappa .
\]
Padding a basis to a \(2\kappa\times2\kappa\) matrix counts at most
\(p^{4\kappa^2}\) row spaces. Summing over all \(m\)-tuples of rows in each space gives
\(\mathbb E_J T_J\le p^{4\kappa^2}[1+(p-1)\alpha^2]^{\kappa m}\).
Markov's inequality applied to \(p^m T_J\) gives \eqref{eq:moment-tail}.
Taking \(\tau_{\rm tail}=e^{m^{7/8}}\) and \(\kappa=\lfloor m^{1/4}\rfloor\) makes its
right side \(o_p(1)\), proving \eqref{eq:radial}.
\end{proof}

\paragraph{Admissible forms.}
For \(T\subseteq[m]\), let \(J_T\) denote the restriction of \(J\) to
\(\F_p^T\), and let \(\operatorname{rad}J_T\coloneqq\{v\in\F_p^T:J_T(v,w)=0\
\forall w\in\F_p^T\}\) be its radical. For a fixed nonempty \(T\) and a
specified nonzero \(v\in\F_p^T\), extending \(v\) to a basis of \(\F_p^T\)
shows that \(v\in\operatorname{rad}J_T\) imposes \(|T|-1\) independent uniform
linear equations on \(J\), an event of probability \(p^{1-|T|}\). Summing over
all \(v\in\F_p^T\) gives
\(\mathbb E_J|\operatorname{rad}J_T|=1+(p^{|T|}-1)p^{1-|T|}<p+1\) (and
\(|\operatorname{rad}J_\varnothing|=1\)). For a random one-use mask \(T\) of
density \(\lambda\), Jensen's inequality at fixed \(J\) gives
\(p^{\mathbb E_T\dim\operatorname{rad}J_T}\le\mathbb E_T|\operatorname{rad}J_T|\).
Averaging over \(J\), the right side is at most \(p+1\) by the fixed-mask count.
Markov's inequality therefore gives
\[
 \Pr_J\!\left\{\mathbb E_T\dim\operatorname{rad}J_T>\sqrt m\right\}
 \le (p+1)p^{-\sqrt m}\le 2^{2-\sqrt m}\le 1/m
 \qquad(m\ge256),
\]
where the last inequality uses \(\sqrt m\ge 2+\log m\) for \(m\ge256\).

A further property concerns the commutation matrices that arise in
Section~\ref{sec:saturation}, after a mask is enlarged to a core \(C\) on which
\(J\) is nonsingular: Schur complements of the core, restricted to a set \(U\) of
added coordinates and a set \(\mathcal I\) of query coordinates.

\begin{lemma}[A probability bound for row answers]\label{lem:list}
Fix a prime \(p\) with \(\ln p\ge336\) and a positive even integer \(m\).
With probability at least \(1-4^m e^{-pm/8}\), a uniform alternating
\(m\times m\) matrix \(J\) has the following property
simultaneously for all disjoint triples \((C,U,\mathcal I)\) of subsets of \([m]\) with
\(J_C\) nonsingular, \(|U|=b_0\) satisfying \(b_0\ln p\le7.515m\), and
\(|\mathcal I|=q\ge0.47m\). Let \(\Gamma\in\F_p^{q\times b_0}\) be the \(\mathcal I\times U\) block
of the Schur complement
\(J_{C^cC^c}-J_{C^cC}J_C^{-1}J_{CC^c}\) of the core \(C\), where \(J_{XY}\)
denotes the submatrix with rows in \(X\) and columns in \(Y\).
For every choice of probability distributions \(\nu_1,\ldots,\nu_q\) on
\(\F_p\), at most \(N_p=p^{\lceil200p/\ln p\rceil}\) words
\(x\in\F_p^{b_0}\) satisfy
\begin{equation}\label{eq:list}
 \prod_{i=1}^q\nu_i\bigl((\Gamma x)_i\bigr)\ \ge\ (2p^{-0.93})^q .
\end{equation}
\end{lemma}
\begin{proof}
Fix \(C,U,\mathcal I\) and condition on a nonsingular \(J_C\) and the entries pairing
\(C\) with \(C^c\). The Schur correction is then fixed, and the disjoint
rectangle \(J_{\mathcal I U}\) still has independent uniform entries. So does \(\Gamma\).

To handle all row distributions at once, round each \(\nu_i(a)\) to
\(\widetilde\nu_i(a)\coloneqq(\lfloor p\nu_i(a)\rfloor+1)/(2p)\). Then
\(\widetilde\nu_i(a)\ge\nu_i(a)/2\) and \(\sum_a \widetilde\nu_i(a)\le1\).
The \(p\) integer parts sum to at most \(p\), so there are at most
\(\binom{2p}{p}\le 2^{2p}\) choices per row.
For fixed rounded weights, at most \(p^{0.93q}\) answer vectors \(y\)
have \(\prod_i \widetilde\nu_i(y_i)\ge p^{-0.93q}\), since the products sum to at
most one. This set contains the answer vector of every word in \eqref{eq:list}.

Put \(r_0=\lceil200p/\ln p\rceil\). The images of \(r_0\) linearly
independent words are independent uniform vectors, so the probability
that all their answers lie in this set is at most \(p^{-0.07qr_0}\).
A union bound over ordered tuples of words and rounded weights gives
\[
 2^{2pq}p^{b_0r_0-0.07qr_0}\le e^{-pq}\le e^{-pm/8}.
\]
Indeed \(b_0/q\le7.515/(0.47\ln p)\), and
\(200[0.07-7.515/(0.47\cdot336)]-2\ln2>1\).
More than \(N_p\) exceptional words would contain \(r_0\) linearly
independent ones. A final union bound over the \(4^m\) triples proves
the claim.
\end{proof}

We call an \(m\times m\) alternating matrix \(J\) \emph{admissible} if it is
nonsingular and satisfies the following three conditions:
\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\renewcommand{\theenumi}{\roman{enumi}}
\item the all-blocklength moment bound \eqref{eq:radial};
\item\label{cond:mask-nullity} \(\mathbb E_T\dim\operatorname{rad}J_T\le\sqrt m\) under the one-use
density-\(\lambda\) mask law; and
\item the bound \eqref{eq:list} for every eligible triple and every choice of row distributions.
\end{enumerate}
For the full mask, the radical count above gives
\(\mathbb E_J(|\operatorname{rad}J|-1)<p\). An even-dimensional alternating
form has even nullity, so a singular one contributes at least \(p^2-1\)
nonzero radical vectors. Its probability is therefore at most \(p/(p^2-1)\).

Suppose now that \(\ln p\ge336\) and \(m\ge p^{16}\) is even.
To bound the probability that \(J\) is nonsingular and fails (i), take
\(\kappa=\lfloor\sqrt m\rfloor\) and \(\tau_{\rm tail}=p^{4\sqrt m}\) in
\eqref{eq:moment-tail}. Since \(m^{3/8}\ge p^6\ge4\ln p\), this multiplier
is at most \(e^{m^{7/8}}\). Thus passing this norm test gives \eqref{eq:radial}
at every blocklength by \(\|B_\alpha^{\otimes n}\|=\|B_\alpha\|^n\).
The probability of failing it while nonsingular is at most
\[
 p^{m+4\kappa^2-8\kappa\sqrt m}
 =p^{4(\kappa-\sqrt m)^2-3m}\le p^{4-3m}\le 1/m .
\]
The fixed-mask count and Jensen estimate above bound the probability of
failing (ii) by \(1/m\). For (iii), the union bound over triples in
Lemma~\ref{lem:list} gives \(4^m e^{-pm/8}\le e^{-m}\le1/m\), since
\(p/8\ge 1+\ln 4\). Adding these three probabilities to the singularity
bound gives
\[
 \Pr_J\{J\text{ is admissible}\}\ge 1-\frac{p}{p^2-1}-\frac{3}{m}.
\]

\subsection{Capacity bounds from output purity}\label{sec:converse}

Fix an admissible form \(J\), a blocklength \(n\ge1\), and an \(n\)-use input
state \(\rho\). For every mask \(T\subseteq[mn]\), define the conditional
output, its \emph{entropy deficit}, and its \emph{normalized purity} by
\[
 \sigma_T\coloneqq E_T\rho,\qquad
 f(T)\coloneqq n\log d-S(\sigma_T),\qquad
 F_T\coloneqq d^n\Tr(\sigma_T^2)
     =\sum_{\supp v\subseteq T}|\Tr(\rho W_v)|^2 .
\]
Then \(f(T)\le\log F_T\), by the entropy bound \(S(\sigma)\ge-\log\Tr\sigma^2\).
Under the product mask law \(P_\mu\) of density \(\mu\), put
\(h(\mu)\coloneqq\mathbb E_{P_\mu} f(T)/(mn)\).
At each mask, \(n\log d\) bounds the entropy of any ensemble's mean output.
A uniform Weyl orbit attains this bound and every orbit member has output
entropy \(S(\sigma_T)\). Since the flag entropy cancels,
\(\chi(\mathcal P^{\otimes n})=mn\sup_\rho h(\lambda)\).

Define the leading rate bounds (in bits per coordinate)
\[
 R_{\mathcal Q}\coloneqq\tfrac12\log\bigl(1+(p-1)\alpha^2\bigr),\qquad
 R_{\mathcal P}\coloneqq\lambda\log(p/k)-R_{\mathcal Q},
\]
and write the Bernoulli relative entropy for \(0<\mu'<1\) as
\(\operatorname{kl}(\mu\Vert\mu')\coloneqq\mu\log(\mu/\mu')+(1-\mu)\log[(1-\mu)/(1-\mu')]\)
(extended continuously to \(\mu\in\{0,1\}\)).

\begin{proposition}[Bounds on the two separate capacities]\label{prop:separate}
For every admissible form \(J\), every blocklength \(n\ge1\), and every input
state \(\rho\),
\begin{equation}\label{eq:renyi2}
 \mathbb E_{P_\alpha}F_T
 =\sum_{x\in\F_p^{mn}}\alpha^{\wt x}|\Tr(\rho W_x)|^2
 \le 2^{mn(R_{\mathcal Q}+2m^{-1/8})}.
\end{equation}
For \(0<\mu<1\), set \(c_\mu\coloneqq\alpha(1-\mu)/[\mu(1-\alpha)]\). Then
\(c_\lambda=k/p\) and
\begin{equation}\label{eq:stationary-tilt}
 \frac{1}{mn}\log\mathbb E_{P_\mu}\bigl[c_\mu^{|T|}F_T\bigr]-\lambda\log c_\mu
 \le R_{\mathcal P}-\operatorname{kl}(\lambda\Vert\mu)+2m^{-1/8}.
\end{equation}
The dilation channel satisfies
\begin{equation}\label{eq:q-upper}
 C(\mathcal Q)/m\le R_{\mathcal Q}+2m^{-1/8}.
\end{equation}
Moreover, for every blocklength \(n\ge1\), every \(n\)-use input \(\rho\), and
every \(\mu\in[0,1]\),
\begin{equation}\label{eq:contact}
 h(\mu)\le R_{\mathcal P}+(\mu-\lambda)\log(p/k)+\operatorname{kl}(\mu\Vert\lambda)+2m^{-1/8}.
\end{equation}
In particular, \(C(\mathcal P)/m\le R_{\mathcal P}+2m^{-1/8}\).
\end{proposition}
\begin{proof}
A mask of density \(\alpha\) contains \(\supp x\) with probability
\(\alpha^{\wt x}\), so \eqref{eq:radial} gives \eqref{eq:renyi2} using
\(e^{nm^{7/8}}\le2^{2nm^{7/8}}\).
For \(0<\mu<1\),
\(P_\mu(T)c_\mu^{|T|}=[(1-\mu)/(1-\alpha)]^{mn}P_\alpha(T)\). Thus for
\(\nu\in[0,1]\),
\[
 \frac1{mn}\log\mathbb E_{P_\mu}[c_\mu^{|T|}F_T]-\nu\log c_\mu
 =\frac1{mn}\log\mathbb E_{P_\alpha}F_T+
 \operatorname{kl}(\nu\Vert\alpha)-\operatorname{kl}(\nu\Vert\mu).
\]
The parameter ratios \(\lambda/\alpha=(p/k)2^{-2R_{\mathcal Q}}\) and
\((1-\lambda)/(1-\alpha)=2^{-2R_{\mathcal Q}}\) give \(c_\lambda=k/p\) and
\(\operatorname{kl}(\nu\Vert\alpha)-\operatorname{kl}(\nu\Vert\lambda)
=\nu\log(p/k)-2R_{\mathcal Q}\).
Taking \(\nu=\lambda\) proves \eqref{eq:stationary-tilt}.
At \(\nu=\mu\), Jensen's inequality and \(f(T)\le\log F_T\) bound \(h(\mu)\)
by the left side, giving \eqref{eq:contact} and its endpoints by continuity.
At \(\mu=\lambda\), Weyl covariance gives the mask capacity bound.

For \(\mathcal Q\), put \(g(\omega)\coloneqq k^{-1}\sum_{x\in I_k}e_p(\omega x)\).
Since \(g(0)=1\) and Parseval gives \(\sum_\omega|g(\omega)|^2=p/k\), a uniform
nonzero multiplier gives \(\mathbb E_{A_i}|g(A_i\omega)|^2=\alpha\) for \(\omega\ne0\).
Expanding the conditional output \(\sigma_A\) in the conjugate Weyl basis and
averaging independently over the \(mn\) multipliers therefore gives
\[
 d^n\mathbb E_A\Tr(\sigma_A^2)
 =\sum_x\alpha^{\wt x}|\Tr(\rho W_x^*)|^2
 \le 2^{mn(R_{\mathcal Q}+2m^{-1/8})}
\]
by \eqref{eq:radial} applied to \(\rho^*\). The flags are independent of the
message, and each conditional mean output has entropy at most \(n\log d\).
Thus \(S(\sigma_A)\ge-\log\Tr(\sigma_A^2)\) and Jensen's inequality bound the Holevo
information of any ensemble by \(mn(R_{\mathcal Q}+2m^{-1/8})\),
giving \eqref{eq:q-upper} at the supremum over \(n\).
\end{proof}

\section{Strict bound for the mask channel}\label{sec:strict}

\subsection{Uniform capacity gap}\label{sec:contact}

\begin{theorem}[Quantitative form]\label{thm:quant}
Fix a prime \(p\) with \(\ln p\ge336\), let \(m\ge p^{16}\) be even, and set
\(\delta_p=1/(2p)\) bits per coordinate. Fix any admissible \(J\) and its channel pair
\(\mathcal P,\mathcal Q\) from Section~\ref{sec:channels}. For every blocklength
\(n\ge1\) and every \(n\)-use input, \(h(\lambda)\le R_{\mathcal P}-\delta_p\).
The individual capacities obey
\[
 C(\mathcal P)/m\le R_{\mathcal P}-\delta_p,\qquad
 C(\mathcal Q)/m\le R_{\mathcal Q}+2m^{-1/8} .
\]
For this same pair and all independently chosen blocklengths \(r,s\ge1\),
\begin{equation}\label{eq:fixed-blocks}
 \frac{\chi(\mathcal P^{\otimes r})}{r}
 +\frac{\chi(\mathcal Q^{\otimes s})}{s}
 +\frac{m\delta_p}{2}
 \ \le\ m\lambda\log(p/k)
 \ \le\ \chi(\mathcal P\otimes\mathcal Q).
\end{equation}
In particular, \(\chi(\mathcal P\otimes\mathcal Q)-C(\mathcal P)-C(\mathcal Q)
\ge m\delta_p/2\). Moreover, a uniformly random alternating form on \(\F_p^m\) is
admissible with probability at least \(1-p/(p^2-1)-3/m\).
\end{theorem}

The proof rules out inputs that approach \(R_{\mathcal P}\) as \(m\) grows,
even when their blocklengths vary. Near saturation, restoring an omitted
coordinate would give a large mean entropy gain (Section~\ref{sec:saturation}).
This gain and the collision estimate yield single-coordinate tests with small
mean rejection (Section~\ref{sec:local}). Section~\ref{sec:record} turns these tests into
queries about a classical word encoded in a quantum register and bounds the
information in that register by its entropy. The probabilities of the query answers give a larger
lower bound on the information in the same register (Section~\ref{sec:parities}).
Section~\ref{sec:finish} uses the contradiction to obtain the uniform margin.

\subsection{Entropy near saturation}\label{sec:saturation}

Fix \(p\) and suppose \(h(\lambda)\to R_{\mathcal P}\) along even \(m\to\infty\),
with admissible forms and arbitrary blocklengths \(n=n(m)\) and inputs \(\rho\).
Put
\(\eta_{\rm sat}=R_{\mathcal P}+2m^{-1/8}-h(\lambda)\ge0\).
All near-saturation errors \(o_p(1)\) below vanish as \(m\to\infty\) and
\(\eta_{\rm sat}\to0\), uniformly over the form, blocklength and input.
The finite secant and completion estimates use only the contact and mean-nullity
bounds, so they also apply to different forms satisfying these bounds.

\paragraph{Supermodularity and convexity.}
Restoring \(i\notin T\) increases \(f(T)\) by
\(D(\sigma_{T\cup\{i\}}\Vert\sigma_T)\): applying \(E_T\) to the first
state gives the second, and \(E_T\) preserves its expectation of \(\log\sigma_T\).
The gain is at most \(\log p\) since erasing \(i\) averages \(p\) unitary conjugates.
For \(T\subseteq T'\) and \(i\notin T'\), \(E_{T\cup\{i\}}\) maps the
pair at \(T'\) to the pair at \(T\). Data processing~\cite{lindblad} thus
makes the gain nondecreasing in \(T\), so \(f\) is supermodular.
Differentiating the product mask law twice expresses \(mn\,h''(\mu)\)
as a sum of expected second differences of \(f\), all nonnegative.

\begin{lemma}[Secant bounds]\label{lem:secant}
For \(0<\eta\le\lambda\) and \(0<2\theta\le1-\lambda\),
\begin{align}
 \log(p/k)-h'(\lambda)
 &\le \frac{\operatorname{kl}(\lambda-\eta\Vert\lambda)+\eta_{\rm sat}}{\eta},
 \label{eq:finite-slope}\\
 h(\lambda+2\theta)-h(\lambda+\theta)
 &\le \theta[2\log(p/k)-h'(\lambda)]
       +\operatorname{kl}(\lambda+2\theta\Vert\lambda)+\eta_{\rm sat}.
 \label{eq:secant}
\end{align}
\end{lemma}
\begin{proof}
Convexity gives \(h(\mu)\ge h(\lambda)+(\mu-\lambda)h'(\lambda)\).
At \(\mu=\lambda-\eta\), compare this tangent with the upper bound
\eqref{eq:contact} to get \eqref{eq:finite-slope}. Subtract the tangent
at \(\mu=\lambda+\theta\) from the same upper bound at \(\mu=\lambda+2\theta\) to get
\eqref{eq:secant}.

On \([0.45,0.55]\), Bernoulli relative entropy has second derivative
\(1/[\mu(1-\mu)\ln2]<5.84\). Its value and slope vanish at \(\lambda\),
so \(\operatorname{kl}(\mu\Vert\lambda)\le2.92(\mu-\lambda)^2\)
throughout this interval. Along a saturating sequence, taking
\(\eta=\max\{m^{-1},\sqrt{\eta_{\rm sat}}\}\) in \eqref{eq:finite-slope}
therefore gives \(h'(\lambda)\ge\log(p/k)-o_p(1)\).
\end{proof}

Differentiating the product law once identifies the slope with the gain
at omitted sites,
\begin{equation}\label{eq:slope}
 \frac{1}{mn}\,\mathbb E_{T\sim P_\lambda}\sum_{i\notin T}
 [f(T\cup\{i\})-f(T)]
 =(1-\lambda)h'(\lambda)\ge(1-\lambda)\log(p/k)-o_p(1).
\end{equation}

\paragraph{Core completion and retained-subsystem entropy.}
In each block put \(\mathcal R=\operatorname{rad}J_T\). The functionals
\(J(\cdot,e_i)|_{\mathcal R}\) for \(i\notin T\) span \(\mathcal R^*\)
because \(J\) is nonsingular and \(\mathcal R\) pairs to zero with \(\F_p^T\).
Add the sites of the first basis in coordinate order to form \(T^\sharp\).
A vector in the enlarged radical pairs to zero with \(\mathcal R\), so
its added coefficients vanish. It then belongs to \(\mathcal R\), and
pairing with the added sites forces it to be zero. Each block thus adds
exactly its nullity. By condition~(\ref{cond:mask-nullity}),
\begin{equation}\label{eq:completion-mean}
 \frac{\mathbb E_T|T^\sharp\setminus T|}{mn}\le m^{-1/2}.
\end{equation}

The nonsingular core and its symplectic orthogonal give a retained factor
\(\mathcal H_{\rm ret}\) and a residual factor of respective dimensions \(p^{|T^\sharp|/2}\) and
\(d_{\rm res}=p^{(mn-|T^\sharp|)/2}\). The core Weyls span the full
retained algebra, so
\(\sigma_{T^\sharp}=\beta\otimes\mathrm{Id}/d_{\rm res}\) with
\(\beta=\Tr_{\rm res}\sigma_{T^\sharp}\). Write \(C=T^\sharp\).
For \(w\in\F_p^{C^c}\), let \(\widetilde w\) be the unique vector
symplectically orthogonal to the core with coordinates \(w\) outside \(C\).
In each block, \(\widetilde w_C=-J_C^{-1}J_{C C^c}w\).
The Weyl operator \(W_{\widetilde w}\) commutes with the full retained
algebra, so it defines a unique operator \(\widehat W_w\) on the residual
factor by
\[
 W_{\widetilde w}=\mathrm{Id}_{\rm ret}\otimes\widehat W_w .
\]
The projected coordinate vectors \(\widetilde e_i\), \(i\in C^c\), have
pairing matrix \(J'\), the blockwise Schur complement of \(J_C\).
Extending words on \(U\subseteq C^c\) by zero on \(C^c\setminus U\) gives
\[
 \mathcal A_{T^\sharp\cup U}
 =\operatorname{End}(\mathcal H_{\rm ret})\otimes
  \operatorname{span}\{\widehat W_w:w\in\F_p^U\}
 \quad (U\subseteq(T^\sharp)^c).
\]
The factorization gives \(2S(\beta)=|T^\sharp|\log p-2f(T^\sharp)\).
Use \(f(T^\sharp)\ge f(T)\), \eqref{eq:completion-mean} and
\(\mathbb Ef(T)/(mn)=R_{\mathcal P}+2m^{-1/8}-\eta_{\rm sat}\), and drop the negative term \(-4m^{-1/8}\), to obtain
\begin{equation}\label{eq:memory}
 \frac{2\mathbb E S(\beta)}{mn}
 \le \lambda\log(k^2/p)+\log[1+(p-1)\alpha^2]+m^{-1/2}\log p+2\eta_{\rm sat}.
\end{equation}
Since \(k^2\le p\) and \(1+(p-1)\alpha^2<2.03\), the limit superior is at most
\(\log(2.03)<1.022\) bits per coordinate.

\subsection{Single-coordinate tests}\label{sec:local}

For a mask \(T\) we seek an effect that accepts the restored state
\(\sigma_{T\cup\{i\}}\) with high mean probability while its conditional
expectation under \(E_T\) is at most \((k/p)\mathrm{Id}\).

\paragraph{Spectral-pair law.}
For states \(\gamma,\sigma\) with \(\supp\gamma\subseteq\supp \sigma\), let \(P_j,Q_l\) be
the spectral projections for their positive eigenvalues \(\gamma_j,\sigma_l\).
The weights \(\gamma_j\Tr(P_jQ_l)\) sum to one. Under this spectral-pair law~\cite{petz},
\(\vartheta=\log(\gamma_j/\sigma_l)\) satisfies
\[
 \mathbb E_*\vartheta=D(\gamma\Vert \sigma),\qquad
 \mathbb E_*2^{\vartheta/2}=\Tr(\gamma^{3/2}\sigma^{-1/2}).
\]
Hilbert--Schmidt Cauchy--Schwarz applied to \(\gamma^{1/2}\) and
\(\gamma^{1/2}\sigma^{-1/2}\gamma^{1/2}\) bounds the last expectation by
\(\|\sigma^{-1/4}\gamma \sigma^{-1/4}\|_2\).
\begin{lemma}[Collision gain at a fixed mask]\label{lem:core-gain}
Fix \(J,n,\rho\) and any mask \(C\subseteq[mn]\). Set \(\sigma\coloneqq\sigma_C\),
\(\gamma_i\coloneqq\sigma_{C\cup\{i\}}\), and
\(G_i\coloneqq\|\sigma^{-1/4}\gamma_i \sigma^{-1/4}\|_2^2\) for \(i\notin C\). Here \(\log G_i\) is the sandwiched R\'enyi divergence of order two~\cite{mdsft,wwy}. If
\(U\subseteq C^c\) includes each site independently with probability
\(0<\eta<1\), then \(1\le G_i\le p\) and for every \(c>0\),
\begin{equation}\label{eq:core-gain}
 \log\mathbb E_U\bigl[c^{|U|}F_{C\cup U}\bigr]
 \ge f(C)+\sum_{i\notin C}\psi_{\eta,c}(G_i),\qquad
 \psi_{\eta,c}(g)\coloneqq\log(1-\eta)+\frac{g}{p}\log\frac{1-\eta+\eta pc}{1-\eta}.
\end{equation}
\end{lemma}
\begin{proof}
Work on \(\supp \sigma\), which contains \(\supp\rho\). For uniform \(y\in\F_p^{C^c}\)
the displacement average is \(\sigma\), so \(M_y\coloneqq p^{-|C^c|}\sigma^{-1/2}V_y\rho V_y^\dagger \sigma^{-1/2}\)
defines a measurement. Under its law \(P(y)=\Tr(\rho M_y)\),
\[
 P(y_i=0)=p^{-1}\Tr(\rho \sigma^{-1/2}\gamma_i \sigma^{-1/2})
 =p^{-1}\Tr(\gamma_i \sigma^{-1/2}\gamma_i \sigma^{-1/2})=G_i/p,
\]
by applying \(E_{C\cup\{i\}}\) inside the trace. Thus \(G_i\le p\). Hilbert--Schmidt Cauchy--Schwarz gives
\(1=\Tr\gamma_i\le\|\sigma^{1/2}\|_2\sqrt{G_i}=\sqrt{G_i}\).
Put \(\varpi(y)=\prod_{i\notin C}(1-\eta+\eta pc\,\mathbf1_{y_i=0})\).
Then \(\mathbb E_P\log \varpi=\sum_{i\notin C}\psi_{\eta,c}(G_i)\), and expanding
the product gives
\(\sigma_\varpi=\mathbb E_y[\varpi(y)V_y\rho V_y^\dagger]=\mathbb E_U[c^{|U|}\sigma_{C\cup U}]\).
Let \(a=\Tr(\rho \sigma_\varpi)>0\). Operator Jensen for the measurement~\cite{jensen}
bounds \(\mathbb E_P\ln(\varpi/a)\) by \(\Tr\rho\ln(\sigma^{-1/2}\sigma_\varpi \sigma^{-1/2}/a)\).

The tangent inequality for \(\ln\) at \(\sigma^{-1}\), on \(\supp \sigma\), gives
\[
 \ln(\sigma^{-1/2}\sigma_\varpi \sigma^{-1/2}/a)+\ln \sigma
 \le a^{-1}\int_0^\infty R_\tau \sigma_\varpi R_\tau\,d\tau-\mathrm{Id},\qquad
 R_\tau=(\sigma^{-1}+\tau\mathrm{Id})^{-1}\sigma^{-1/2}.
\]
This is the derivative of the integral formula for \(\ln\), with
\(\int_0^\infty R_\tau^2\,d\tau=\mathrm{Id}\) on the support.
For \(x=E_{C\cup U}\rho\), both \(x\) and \(R_\tau\) belong to its mask
algebra (extend \(R_\tau\) by zero). Thus
\(\Tr(\rho R_\tau xR_\tau)=\Tr(xR_\tau xR_\tau)\le\Tr(x^2R_\tau^2)\)
by Hilbert--Schmidt Cauchy--Schwarz. Since \(\supp x\subseteq\supp \sigma\),
integration gives at most \(\Tr(x^2)=\Tr(\rho x)\).
Averaging with weight \(c^{|U|}\) bounds the integral against \(\rho\) by \(a\).
As \(\Tr(\rho\ln \sigma)=\Tr(\sigma\ln \sigma)\), we get
\(\mathbb E_P\log \varpi\le S(\sigma)+\log a\).
Now \(d^n a=\mathbb E_U[c^{|U|}F_{C\cup U}]\), giving \eqref{eq:core-gain}.
\end{proof}

For \(T\sim P_\lambda\), take \(\sigma=\sigma_T\) and
\(\gamma_i=\sigma_{T\cup\{i\}}\) for \(i\notin T\). Averaging the \(p\)
coordinate conjugates of \(\gamma_i\) gives \(\sigma\), so \(\gamma_i\le p\sigma\).
Write
\[
 \langle g\rangle\coloneqq\frac{1}{mn}\,\mathbb E_T\sum_{i\notin T}g_i(T),
 \qquad \langle1\rangle=1-\lambda.
\]

\begin{lemma}[A test for a single additional coordinate]\label{lem:local-test}
Write \(\mathbb E_{\rm o}g=\langle g\rangle/(1-\lambda)\) for the
normalized average over omitted sites. For \(0<\eta\le1/2\),
\begin{equation}\label{eq:finite-tilt}
 \mathbb E_{\rm o}(kG_i/p)\le
 \frac{k[-\ln(1-\eta)+(\ln2)\eta_{\rm sat}/(1-\lambda)]}
      {\ln\!\left(1+\dfrac{\lambda k\eta}{\lambda+(1-\lambda)\eta}\right)}.
\end{equation}
For \(0<\omega\le1\), let \(\xi=\vartheta-\log(p/k)\) under the normalized
omitted-site spectral-pair law and put \(\phi(x)=2^{x/2}-1-(\ln2)x/2\).
For each input and mask there are effects with \(E_T(L_i)\le(k/p)\mathrm{Id}\) and
\begin{equation}\label{eq:finite-bin}
 \frac{\langle\Tr(\gamma_i L_i)\rangle}{1-\lambda}
 \ge 2^{-\omega}\bigl(1-5\sqrt{\mathbb E\phi(\xi)}/\omega\bigr)_+^2 .
\end{equation}
Along the saturating sequence one can thus choose effects \(0\le L_i\le\mathrm{Id}\) in \(\mathcal A_{T\cup\{i\}}\)
such that
\begin{equation}\label{eq:local-test}
 \bigl\langle 1-\Tr(\gamma_i L_i)\bigr\rangle\longrightarrow 0,
 \qquad
 E_{T}(L_i)\le(k/p)\mathrm{Id}
 \quad\text{for every }T\text{ and }i\notin T.
\end{equation}
\end{lemma}
\begin{proof}
Write \(d_i=D(\gamma_i\Vert \sigma)\), with \(G_i\) as in Lemma~\ref{lem:core-gain}.
Add each omitted coordinate to \(T\) independently with probability \(\eta\).
The enlarged mask \(T'\) has density \(\mu=\lambda+(1-\lambda)\eta\).
Apply \eqref{eq:core-gain} at \(T\), add \(|T|\log c_\mu\) on both sides, and
average. Jensen's inequality and \eqref{eq:stationary-tilt} give
\[
 h(\lambda)+\langle\psi_{\eta,c_\mu}(G_i)\rangle
 \le \frac{1}{mn}\log\mathbb E_{P_\mu}[c_\mu^{|T'|}F_{T'}]-\lambda\log c_\mu
 \le R_{\mathcal P}+2m^{-1/8} .
\]
Substitution of \(c_\mu\) gives
\[
 (\ln2)\psi_{\eta,c_\mu}(G)=\ln(1-\eta)
 +\frac Gp\ln\!\left(1+\frac{\lambda k\eta}{\lambda+(1-\lambda)\eta}\right).
\]
Thus \(\langle\psi_{\eta,c_\mu}(G_i)\rangle\le\eta_{\rm sat}\) gives
\eqref{eq:finite-tilt}. At fixed \(p\), take
\(\eta=\max\{\sqrt{\eta_{\rm sat}},m^{-1}\}\) along the saturating sequence.
Then \(\eta\to0\) and \(\eta_{\rm sat}/\eta\to0\). Dividing numerator and
denominator by \(k\eta\) shows that the right side of \eqref{eq:finite-tilt}
tends to one, while \eqref{eq:slope} gives
\(\langle d_i\rangle\ge(1-\lambda)\log(p/k)-o_p(1)\).

The spectral-pair identities give
\(\mathbb E_*\xi=d_i-\log(p/k)\) and
\(\mathbb E_*2^{\xi/2}\le\sqrt{kG_i/p}\). Since \(\sqrt z-1\le(z-1)/2\),
\begin{equation}\label{eq:eigenpair}
 0\le \mathbb E_*\phi(\xi)
 \le\tfrac12\bigl[kG_i/p-1-(\ln2)(d_i-\log(p/k))\bigr].
\end{equation}
Averaging over omitted sites gives \(\mathbb E\phi(\xi)=o_p(1)\) along the
saturating sequence. Since \(\phi\) vanishes only at zero and increases
away from it, a typical pair of eigenvalues has ratio close to \(p/k\).
This suggests rescaling \(\gamma_i\) by \(k/p\) and testing whether the two
log-eigenvalues fall in the same interval.

Bin the positive spectra of \((k/p)\gamma_i\) and \(\sigma\) on the log scale in intervals
\([a,a+\omega)\) with bin origin \(a_0\in[0,\omega)\) and \(a\in a_0+\omega\mathbb Z\). Write \(P_a,Q_a\) for the
respective projections. Measuring first \(Q_a\), then \(P_a\), and accepting
a match with probability \(2^{-\omega}\) gives the effect
\[
 L(a_0)=2^{-\omega}\sum_a Q_aP_aQ_a
    =2^{-\omega}\Omega(a_0)\Omega(a_0)^\dagger,\qquad \Omega(a_0)=\sum_a Q_aP_a .
\]

Since \(P_a\le(k/p)2^{-a}\gamma_i\), \(E_T\gamma_i=\sigma\) and
\(Q_a \sigma Q_a\le2^{a+\omega}Q_a\), the bimodule property gives
\(E_T L(a_0)\le(k/p)\sum_a Q_a\le(k/p)\mathrm{Id}\).
Even nearby log-eigenvalues can lie on opposite sides of a bin edge.
We therefore average over the position of the edges, taking
\(L_i=\mathbb E_{a_0} L(a_0)\) for a uniform offset.
It belongs to \(\mathcal A_{T\cup\{i\}}\) and obeys the same bound.

A spectral pair at log-distance \(|\xi|\) shares a bin with probability
\((1-|\xi|/\omega)_+\). For fixed \(a_0\) the match probability
\(\Tr(\gamma_i\Omega(a_0))\) has square at most \(2^\omega\Tr(\gamma_i L(a_0))\)
by Cauchy--Schwarz. Averaging over offsets, masks and omitted coordinates
and applying Jensen gives
\[
 \frac{\langle\Tr(\gamma_i L_i)\rangle}{1-\lambda}
 \ge 2^{-\omega}\bigl[\mathbb E(1-|\xi|/\omega)_+\bigr]^2 .
\]
On \([-1,1]\), \(\phi''(x)\ge(\ln2)^2/(4\sqrt2)>2/25\). Since \(\phi(0)=\phi'(0)=0\)
and \(\phi\) increases away from zero, \(\min(x^2,1)\le25\phi(x)\) on \(\mathbb R\).
For \(0<\omega\le1\), the mean mismatch is therefore at most
\(\mathbb E\min(|\xi|,1)/\omega\le5\sqrt{\mathbb E\phi(\xi)}/\omega\),
which proves \eqref{eq:finite-bin}. For any common upper bound
\(\bar\Delta=o_p(1)\) on \(\mathbb E\phi(\xi)\), the width
\(\omega=\max\{m^{-1},(25\bar\Delta)^{1/4}\}\) makes the mismatch at most
\(\omega\to0\) for every input in the bound, including at zero defect.
This proves \eqref{eq:local-test}.
\end{proof}

For \(i\notin T^\sharp\), mask intersection gives
\(E_{T^\sharp}(L_i)=E_T(L_i)\le(k/p)\mathrm{Id}\).
Adding \(i\) to the core generates one residual Weyl direction.
Let \(P^{\rm res}_{i,x}\) project onto the eigenvalue \(e_p(x)\) of
\(\widehat W_{e_i}\). Each projection has rank \(d_{\rm res}/p\), so
\[
 L_i=\sum_{x\in\F_p}L_{i,x}\otimes P^{\rm res}_{i,x},\qquad
 0\le L_{i,x}\le\mathrm{Id},\qquad \sum_x L_{i,x}\le k\,\mathrm{Id}.
\]
The last inequality follows by averaging over the residual factor.

\subsection{Quantum register for linear tests}\label{sec:record}

Given the core \(T^\sharp\), include each remaining site independently
in \(U\) with probability \(t=15/\ln p\). The sites outside
\(T^\sharp\cup U\) are the queries. For a quantity \(g_i\) on these sites put
\[
 \mathbb E_{\rm q}g_i=
 \frac{\mathbb E_{T,U}\sum_{i\notin T^\sharp\cup U}g_i}
      {\mathbb E_{T,U}[mn-|T^\sharp\cup U|]}.
\]
Write \(\sigma'=\sigma_{T^\sharp\cup U}\) and
\(\gamma'_i=\sigma_{T^\sharp\cup U\cup\{i\}}\).

\begin{lemma}[Entropy increments for an enlarged mask]\label{lem:enlarged-mask}
For \(0<t\le1/2\), put \(\theta=(1-\lambda)t\). Whenever the expected
query count is positive,
\begin{align}
 \frac{\mathbb E[f(T^\sharp\cup U)-f(T^\sharp)]}{mn}
 &\ge \theta h'(\lambda)-(\log p)/\sqrt m,\label{eq:finite-gain}\\
 (\theta-t/\sqrt m)\mathbb E_{\rm q}D(\gamma'_i\Vert\sigma')
 &\le h(\lambda+2\theta)-h(\lambda+\theta)+(\log p)/\sqrt m .\label{eq:finite-query-d}
\end{align}
Along the saturating sequence, for fixed \(t\) with \(\lambda+2\theta\le0.55\),
\begin{align}
 \mathbb E_{\mathrm q}D(\gamma_i'\Vert \sigma')
   &\le\log(p/k)+6t+o_p(1),\label{eq:enlarged-d}\\
 \frac{1}{mn}\,\mathbb E_{T,U}\bigl[f(T^\sharp\cup U)-f(T^\sharp)\bigr]
   &\ge t(1-\lambda)\log(p/k)-o_p(1).\label{eq:gain}
\end{align}
\end{lemma}
\begin{proof}
Couple sparse additions at probabilities \(\eta=0,t,2t\) using one uniform
draw per site, and write \(U_\eta\) for the additions outside the core.
The completed mask contains the product mask of density
\(\lambda+(1-\lambda)\eta\) and differs only on \(T^\sharp\setminus T\).
Thus its normalized mean deficit exceeds \(h(\lambda+(1-\lambda)\eta)\)
by a quantity in \([0,(\log p)/\sqrt m]\). Put \(\theta=(1-\lambda)t\).
Subtracting at \(0,t\), the mean gain in \eqref{eq:gain} is at least
\(\theta h'(\lambda)-(\log p)/\sqrt m\) by convexity.

Each query joins \(U_{2t}\) with conditional probability \(t/(1-t)\).
Supermodularity bounds the sum of the individual gains by their joint
gain. Subtracting at \(t,2t\) gives \eqref{eq:finite-query-d}, since the mean query fraction is at least
\((1-t)(1-\lambda-m^{-1/2})\) by \eqref{eq:completion-mean}.
Dividing by \(\theta-t/\sqrt m\) along the sequence and using
Lemma~\ref{lem:secant} gives an excess of at most
\(2.92(2\theta)^2/\theta+o_p(1)\le6t+o_p(1)\), since \(\theta\le t/2\).
\end{proof}

\paragraph{Encoding the classical word.}
Fix the masks \(T,U\), and let \(J'\) denote the alternating form in the
projected residual basis. Because \(\sqrt{\sigma'}\in\mathcal A_{T^\sharp\cup U}\) by
functional calculus (even when \(J'\) restricted to \(U\) is singular), and the
residual Weyls \(\widehat W_w\) (\(w\in\F_p^U\)) are orthonormal under the
normalized residual trace, there exist unique operators \(C_w\) on
\(\mathcal H_{\rm ret}\) such that
\begin{equation}\label{eq:fourier}
 \sqrt{d_{\rm res}\,\sigma'}=\sum_{w\in\F_p^U}C_w\otimes\widehat W_w,
 \qquad
 \sum_{w\in\F_p^U}\|C_w\|_2^2=1,
\end{equation}
where \(\|C_w\|_2^2=\Tr(C_w^\dagger C_w)\) uses the ordinary trace on
\(\mathcal H_{\rm ret}\). Define a classical random word \(X\in\F_p^U\) with
distribution \(\Pr(X=w)\coloneqq\|C_w\|_2^2\), and an auxiliary quantum register
\(Z\) consisting of \(\mathcal H_{\rm ret}\) together with a conjugate copy. For
each word \(w\) of positive probability, let the conditional state \(\zeta_w\)
of \(Z\) be the pure state with unit vector
\(\operatorname{vec}C_w/\|C_w\|_2\), under the vectorization convention
\(\langle\operatorname{vec}C,(F\otimes G^*)\operatorname{vec}C\rangle
=\Tr(C^\dagger F C G)\) for Hermitian \(F,G\).

\begin{lemma}[Entropy bounds for the Fourier coefficients]\label{lem:record-entropy}
For every fixed pair of masks \(T,U\), the auxiliary ensemble \((X,Z)\)
satisfies
\begin{align}
 I(X:Z)&\le 2S(\beta),\label{eq:record-upper}\\
 H(X)&\ge S(\sigma_{T^\sharp})-S(\sigma')=f(T^\sharp\cup U)-f(T^\sharp).\label{eq:word-entropy}
\end{align}
\end{lemma}
\begin{proof}
Taking the normalized residual trace of \eqref{eq:fourier} times its adjoint
in either order gives \(\sum_w C_wC_w^\dagger=\sum_w C_w^\dagger C_w=\beta\).
The pure-state ensemble therefore has average marginals \(\beta,\beta^*\),
so subadditivity gives \eqref{eq:record-upper}.

Dephase the pure state of \(\Psi=\operatorname{vec}\sqrt{\sigma'}\) along its
orthogonal Fourier components in \eqref{eq:fourier}. The resulting state
\(\tau\) has eigenvalues \(\Pr(X=w)\) and
\(D(|\Psi\rangle\langle\Psi|\Vert\tau)=H(X)\).
Tracing out the purifying factors gives \(\sigma'\) and
\(\sum_w C_wC_w^\dagger\otimes\mathrm{Id}/d_{\rm res}=\sigma_{T^\sharp}\),
respectively, since each residual Weyl is unitary. Data processing gives
\(H(X)\ge D(\sigma'\Vert\sigma_{T^\sharp})=S(\sigma_{T^\sharp})-S(\sigma')\).
\end{proof}

Next, we transfer the single-coordinate tests \(L_i\) of
Lemma~\ref{lem:local-test} onto the register \(Z\) to test the linear queries
\((J'X)_i\).

\begin{proposition}[Tests for the commutator shifts]\label{prop:shift-tests}
For each query coordinate \(i\notin T^\sharp\cup U\), there exist binary
acceptance effects \(0\le\Pi_{i,s}\le\mathrm{Id}\) on \(Z\) (\(s\in\F_p\))
satisfying \(\sum_{s\in\F_p}\Pi_{i,s}\le k\,\mathrm{Id}\). Writing
\(\varepsilon_i\coloneqq1-\mathbb E_X\Tr(\zeta_X\Pi_{i,(J'X)_i})\) for the mean
rejection probability of the true answer \((J'X)_i\) at fixed masks, put \(\delta_i=1-\Tr(\gamma_i'L_i)\).
For every \(c>0\),
\begin{equation}\label{eq:finite-shift}
 1-\mathbb E_{\rm q}\varepsilon_i
 \ge \frac pk\left[
 2^{-\mathbb E_{\rm q}D(\gamma'_i\Vert\sigma')}(1+c)^{-2\mathbb E_{\rm q}\delta_i}
 -\frac{1+2c}{c^2}\right].
\end{equation}
Along the saturating sequence, for \(t=15/\ln p\),
\begin{equation}\label{eq:rejection}
 \mathbb E_{\rm q}\varepsilon_i\le1-2^{-6t}+o_p(1).
\end{equation}
\end{proposition}
\begin{proof}
Write \(L=L_i\) and \(\delta_i=1-\Tr(\gamma_i'L)\).
Since \(L\in\mathcal A_{T\cup\{i\}}\) and
\(E_{T\cup\{i\}}\gamma_i'=\gamma_i\), this is also the rejection on \(\gamma_i\).

In the decomposition \(L=\sum_x L_{i,x}\otimes P^{\rm res}_{i,x}\),
the blocks are effects with \(\sum_x L_{i,x}\le k\,\mathrm{Id}\). Set
\begin{equation}\label{eq:shift-effect}
 \Pi_{i,s}\coloneqq k^{-1}\sum_x L_{i,x+s}\otimes L_{i,x}^* .
\end{equation}
Bounding the second factor by the identity gives \(0\le\Pi_{i,s}\le\mathrm{Id}\);
summing over \(s\) separates the two block sums and gives
\(\sum_s\Pi_{i,s}\le k\,\mathrm{Id}\).

Taking adjoints in \eqref{eq:fourier} gives \(C_{-w}=C_w^\dagger\).
Since \(\widehat W_{e_i}\widehat W_w=e_p((J'w)_i)\widehat W_w\widehat W_{e_i}\),
\(\widehat W_w\) sends the residual eigenspace labeled \(x\) to the one labeled \(x+(J'w)_i\). Cross terms \(v,w\in\F_p^U\)
have zero residual trace unless \(w-v\) lies on the \(i\)th axis, since
the eigenprojections are linear combinations of Weyls on that axis.
As \(i\notin U\), only \(v=w\) survives, and each matched projection
has normalized trace \(1/p\). Thus
\begin{equation}\label{eq:shift-readout}
 \Tr(L\sqrt{\sigma'}L\sqrt{\sigma'})
 =\frac1p\sum_{w,x}\Tr(C_w^\dagger L_{i,x+(J'w)_i}C_w L_{i,x})
 =\frac{k}{p}(1-\varepsilon_i),
\end{equation}
where the last equality is \eqref{eq:shift-effect} evaluated on the
vectorized coefficients.

It remains to lower-bound the left side of \eqref{eq:shift-readout}.
For this estimate abbreviate \(\gamma=\gamma_i'\), \(\sigma=\sigma'\).
Averaging the \(p\) conjugates of \(\gamma\) at the query site gives
\(\sigma\), so \(\gamma\le p\sigma\). Work on \(\supp\sigma\) and compress
\(L\) to that space. This preserves the traces \(\Tr(\gamma L)\), \(\Tr(\sigma L)\), and
\(\Tr(L\sqrt\sigma L\sqrt\sigma)\).

The Gibbs variational inequality and
\(\ln(1+cx)\ge x\ln(1+c)\) on \([0,1]\) give
\[
 (1+c)^{2(1-\delta_i)}2^{-D(\gamma\Vert\sigma)}
 \le \Tr\exp\bigl(\ln\sigma+2\ln(\mathrm{Id}+cL)\bigr)
 \le \Tr\bigl[(\sqrt\sigma(\mathrm{Id}+cL))^2\bigr].
\]
To see the second inequality~\cite{araki}, put
\(\mathsf{F}_j=\sigma^{1/j}(\mathrm{Id}+cL)^{2/j}\).
Schatten H\"older and cyclicity of the trace give
\(\Tr(\mathsf{F}_{2j}^{2j})\le\Tr[(\mathsf{F}_{2j}^\dagger \mathsf{F}_{2j})^j]=\Tr(\mathsf{F}_j^j)\).
Iterating from \(j=2\) and taking the Lie product limit bounds the exponential
trace by \(\Tr(\mathsf{F}_2^2)\).

Expanding the square gives
\(1+2c\Tr(\sigma L)+c^2\Tr(L\sqrt\sigma L\sqrt\sigma)\).
Substitute \eqref{eq:shift-readout} for the last trace and use
\(\Tr(\sigma L)\le1\) and \((1+c)^2/c^2\ge1\).
Jensen's inequality for the exponential gives \eqref{eq:finite-shift}
under the query law.

Along the saturating sequence the queries are a subset of the omitted
sites, so their expected total local rejection is \(o_p(mn)\) by
\eqref{eq:local-test}. The mean query fraction stays positive by
\eqref{eq:completion-mean}, hence \(\mathbb E_{\rm q}\delta_i\to0\).
For \(t=15/\ln p\le15/336\), we have \(\lambda+2\theta<0.55\).
At fixed \(p,c\), \eqref{eq:enlarged-d} and \eqref{eq:finite-shift}
give \(\liminf_m(1-\mathbb E_{\rm q}\varepsilon_i)\ge2^{-6t}-(p/k)(1+2c)/c^2\).
Letting \(c\to\infty\) gives \eqref{eq:rejection}.
\end{proof}

\subsection{Mutual information from the query tests}\label{sec:parities}

Within a single block, write \(x\in\F_p^{b_0}\) for the word on the \(b_0\)
added coordinates and \(\Gamma\in\F_p^{q\times b_0}\) for the
query-by-added-coordinate submatrix of the residual form \(J'\), so \(\Gamma x\)
lists the \(q\) query answers in that block. Because \(J'\) is the blockwise
Schur complement of the core minor (Section~\ref{sec:saturation}), \(\Gamma\) is
the matrix of Lemma~\ref{lem:list}. We use \eqref{eq:list} to bound
the entropy of a fresh answer and the binary tests of
Proposition~\ref{prop:shift-tests} to bound its entropy given \(Z\).

\begin{remark}[Why sample rows?]
Even if \(b_0>0\) independent rows determine \(X\) and their true answers are
always accepted, the per-row bound \(\log k+1\) gives only
\(I(X:Z)\ge H(X)-b_0(\log k+1)\). At the benchmark \(H(X)=b_0\log(p/k)\)
this lower bound is negative because \(\log(p/k^2)<1\). A lower bound on
the entropy of a random answer lets us use fewer rows.
\end{remark}

\begin{lemma}[Information from independent row queries]\label{lem:row-queries}
Let \(\Gamma\in\F_p^{q\times b_0}\) (\(q\ge1\)) satisfy the probability
bound \eqref{eq:list} of Lemma~\ref{lem:list}. Let \(X\in\F_p^{b_0}\) be a
random word encoded in a quantum register \(Z\), and for each row \(i\in[q]\)
suppose effects \(0\le\Pi_{i,s}\le\mathrm{Id}\) (\(s\in\F_p\)) satisfy
\(\sum_s\Pi_{i,s}\le k\,\mathrm{Id}\). Set \(Y_i\coloneqq(\Gamma X)_i\) and let
\(\varepsilon_i\) be the probability that \(\Pi_{i,Y_i}\) rejects the
conditional state of \(Z\), averaged over \(X\). Then
\begin{equation}\label{eq:row-queries}
 I(X:Z)\ge 0.424\bigl[H(X)-\log(1+b_0\log p)-\log N_p-\log p\bigr]
          -\frac{b_0\log(p/k)}{q}\sum_{i=1}^q\varepsilon_i.
\end{equation}
\end{lemma}
\begin{proof}
First suppose \(X\) is uniform on \(K\) words. Draw
\(\ell=\max\{0,\lfloor\log_p(K/N_p)\rfloor\}\) independent uniform rows
\(R\), independently of \(XZ\), and let \(Y_R\) be their answers.
For fixed first \(j<\ell\) rows, the previous answers partition the words
into at most \(p^j\) classes. In each class use its conditional answer
distributions as the \(\nu_i\) in \eqref{eq:list}. At most \(N_p\) words
per class are exceptional, hence at most a fraction \(p^jN_p/K\le1/p\)
of all words. For each remaining word the mean of \(-\log\nu_i(Y_i)\)
over a fresh row is at least \(0.93\log p-1\). Averaging over words
and summing by the chain rule gives
\[
 H(Y_R\mid R)\ge\ell(1-1/p)(0.93\log p-1)\ge0.927\ell\log p .
\]

With \(Z\), apply the test \(\Pi_{i,Y_i}\) to the true answer and to
an independent uniform answer paired with the same register marginal.
The two acceptance probabilities are \(1-\varepsilon_i\) and at most
\(k/p\). Binary data processing gives
\(\log p-H(Y_i\mid Z)\ge(1-\varepsilon_i)\log(p/k)-1\).
By strong subadditivity, \(H(Y_R\mid Z,R)\le(\ell/q)\sum_i H(Y_i\mid Z)\).
Subtracting and using \(I(X:Z)\ge I(Y_R:Z\mid R)\) gives
\[
 I(X:Z)\ge0.424\ell\log p
 -\frac{\ell\log(p/k)}{q}\sum_i\varepsilon_i ,
\]
since \(k\le\sqrt p\) and \(0.927\log p-\log k-1\ge0.424\log p\).

For general \(X\), order the \(N=p^{b_0}\) words by decreasing mass
\(\pi_j\), with \(\pi_{N+1}=0\). Draw \(K=j\) with probability
\(j(\pi_j-\pi_{j+1})\), then draw \(X\) uniformly from the first \(K\)
words. Telescoping gives each word its original mass. Prepare \(Z\)
from \(X\) as before, so \(I(X:Z)\ge I(X:Z\mid K)\) and the conditional
test errors average to \(\varepsilon_i\). Gibbs' inequality against
weights proportional to \(1/j\), and \(\operatorname{rank}(X)\le K\), give
\[
 H(X)\le\mathbb E\log K+\log\sum_{j=1}^N j^{-1}
       \le\mathbb E\log K+\log(1+b_0\log p).
\]
Average the uniform bound conditional on \(K\), using \(\ell\le b_0\)
and \(\ell\log p\ge\log K-\log N_p-\log p\), to obtain \eqref{eq:row-queries}.
\end{proof}

\paragraph{Block-by-block application.}
The following estimate allows the \(n\) blocks of size \(m\) to have different
nonsingular forms, each satisfying the bounds on mean nullity and on the row answers.
A block is regular if it has at least \(0.47m\) queries and at most
\(0.501tm\) restored sites, where \(t=15/\ln p\). To bound the failure
probability, toss the restoration coins before completing the core. Among
the initially omitted sites, the counts of tails and heads are binomial
with respective means \((1-\lambda)(1-t)m>0.477m\) and
\((1-\lambda)tm\le tm/2\). Chebyshev's inequality bounds the probabilities
of fewer than \(0.475m\) tails and more than \(0.501tm\) heads by
\(1/[4(0.002)^2m]\) and \(1/[2(0.001)^2tm]\), respectively.
Completion removes at most \(0.005m\) of these sites except with probability
\(200/\sqrt m\) by \eqref{eq:completion-mean} for one block. The remaining
tails are the queries and the remaining heads are the restorations.
A union bound therefore gives
\[
 \Pr\{\text{irregular block}\}\le \Delta_{\rm irr}(m)\coloneqq 200/\sqrt m+10^6/(tm).
\]

Fix the masks and write \(X=(X_1,\ldots,X_n)\) by blocks. In each regular
block \(j\), apply Lemma~\ref{lem:row-queries} conditional on \(X_{<j}\):
the block-diagonal residual form makes every row depend only on \(X_j\), and
the conditional test errors average to the original errors. The row count
satisfies \(b_0\ln p\le0.501tm\ln p=7.515m\) and \(b_0/q\le(0.501/0.47)t<1.07t\).
For an irregular block use \(I(X_j:Z\mid X_{<j})\ge0\) and
\(H(X_j\mid X_{<j})\le m\log p\). Summing by the chain rule and averaging
over the masks gives
\begin{equation}\label{eq:record-lower}
\begin{aligned}
 \frac{\mathbb E I(X:Z)}{mn}
 &\ge 0.424\left[\frac{\mathbb E H(X)}{mn}
 -\Delta_{\rm irr}(m)\log p-\frac{\log(1+m\log p)+\log N_p+\log p}{m}\right]\\
 &\quad-\frac{1.07t\log(p/k)}{mn}\,\mathbb E\sum_{i\notin T^\sharp\cup U}\varepsilon_i .
\end{aligned}
\end{equation}
At fixed \(p\), both correction terms inside the brackets vanish uniformly in \(n\).

\subsection{Proof of the uniform gap}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{thm:quant}]
Along any saturating sequence, \eqref{eq:memory} and \eqref{eq:record-upper}
give \(\limsup_m\mathbb E I(X:Z)/(mn)\le\log(2.03)<1.022\).
By \eqref{eq:gain} and \eqref{eq:word-entropy}, the same ensemble satisfies
\[
 \liminf_m\frac{\mathbb E H(X)}{mn}\ge t(1-\lambda)\log(p/k)
 \ge \frac{15}{\ln p}\cdot0.4999\cdot\frac{\log p}{2}
 >5.40 .
\]
The mean query fraction is at most \(1-\lambda\le1/2\). Since
\(k\ge0.999\sqrt p\), we have \(\log(p/k)\le0.501\log p\).
By \eqref{eq:rejection}, the limiting row-error penalty in
\eqref{eq:record-lower} is therefore at most
\[
 \frac{1.07\cdot0.501\cdot15}{2\ln2}(1-2^{-6t})<0.985
 \qquad (t\le15/336).
\]
Thus the same register satisfies
\[
 \liminf_m\frac{\mathbb E I(X:Z)}{mn}
 \ge0.424\cdot5.40-0.985>1.30,
\]
contradicting the upper bound.

If the uniform shortfall failed, there would be successively larger even
\(m_j\), admissible forms, blocklengths, and inputs with
\(h(\lambda)>R_{\mathcal P}-1/j\). By \eqref{eq:contact}, these inputs
would form a saturating sequence, contradicting the two bounds above.
Hence some \(\delta_p>0\) gives \(h(\lambda)\le R_{\mathcal P}-\delta_p\)
uniformly for all sufficiently large even \(m\).
Weyl covariance gives the mask capacity bound. Once \(2m^{-1/8}\le\delta_p/2\),
\eqref{eq:q-upper} and \(R_{\mathcal P}+R_{\mathcal Q}=\lambda\log(p/k)\)
give \eqref{eq:fixed-blocks} for all \(r,s\ge1\), with the Bell bound from
Proposition~\ref{prop:bell}. Taking the two suprema independently gives the
capacity separation. The finite estimates following Lemma~\ref{lem:heterogeneous}
give the stated value of \(\delta_p\). The finite count in
Sec.~\ref{sec:moment} gives the claimed admissibility probability for the
same range of \(m\).
\end{proof}

\section{Moment bounds and two-use codes}\label{sec:sharp}

This section shows why the weighted-moment purity bounds of
Proposition~\ref{prop:separate}, including a scalar tilt at any mask density,
cannot by themselves witness a separation. It also exhibits explicit two-use
codes that saturate the leading exponent of
Lemma~\ref{lem:radial} when \(p\equiv1\pmod4\).

\paragraph{Barrier for purity bounds.}
At any mask density \(\mu\in(0,1)\), the leading terms of the collision bounds
in Proposition~\ref{prop:separate} sum to
\(\mu\log(p/k)+\operatorname{kl}(\mu\Vert\lambda)\) per coordinate, meeting the
Bell rate \(\mu\log(p/k)\) exactly at \(\mu=\lambda\). For any scalar
tilt \(c>0\), put \(d_c=1-\mu+c\mu\) and \(\beta=c\mu/d_c\).
The product mask law gives
\(\mathbb E_{P_\mu}[c^{|T|}F_T]=d_c^{mn}\mathbb E_{P_\beta}F_T\).
Write \(B_{\alpha'}\) for the doubled-Weyl operator at weight \(\alpha'\).
Bounding the last moment by \(\|B_\beta\|^n\) as in Lemma~\ref{lem:radial}
gives the mask estimate \(-\mu\log c+\log d_c+m^{-1}\log\|B_\beta\|\)
per coordinate. The dilation estimate is \(m^{-1}\log\|B_\alpha\|\).
For every nonsingular \(J\) and every weight \(\alpha'\in[0,1]\), Weyl orthogonality gives
\[
 \|B_{\alpha'}\|^2\ge p^{-m}\Tr B_{\alpha'}^2
 =\sum_{v\in\F_p^m}(\alpha')^{2\wt v}=(1+(p-1)(\alpha')^2)^m .
\]
Applying this inequality at \(\alpha'=\alpha,\beta\), the sum of the two estimates
is at least \(\mu\log(p/k)\), since Cauchy--Schwarz and weighted AM--GM give
\[
 \sqrt{\bigl(1+(p-1)\alpha^2\bigr)\bigl[(1-\mu+c\mu)^2+(p-1)(c\mu)^2\bigr]}
 \ge 1-\mu+\mu cp/k
 \ge(cp/k)^\mu.
\]
\paragraph{Two-use pair states for \(p\equiv1\pmod4\).}
The trace-square bound above makes the operator-norm exponent sharp. When
\(p\equiv1\pmod4\), a pure two-use stabilizer state attains the leading
exponent of the Weyl moment itself at every weight.

\begin{proposition}[Pair states]\label{prop:pair}
Let \(p\equiv1\pmod4\) and choose \(\iota\in\F_p\) with \(\iota^2=-1\). For
every nonsingular alternating form \(J\), there exists a pure two-use state
\(\rho\) satisfying
\[
 |\Tr(\rho W_x)|=\mathbf 1_{\{x\in\mathcal G\}},\qquad
 \mathcal G\coloneqq\{(v,\iota v):v\in\F_p^m\}.
\]
Its weighted Weyl moment is \((1+(p-1)(\alpha')^2)^m\) for every
\(0\le\alpha'\le1\). Encoding via the Weyl orbits of \(\rho\) and \(\rho^*\)
yields the single-channel lower bounds
\begin{align*}
 C(\mathcal P)/m &\ge \tfrac12\lambda^2\log p,\\
 C(\mathcal Q)/m &\ge
 \tfrac12\bigl[\log(p/k^2)+(p/k^2)\,\mathbb E(\nu\log\nu)\bigr],
\end{align*}
where \(\nu\coloneqq|I_k\cap(Y+AI_k)|\) for independent uniform
\(Y\in\F_p\) and \(A\in\F_p^\times\) (with \(0\log0\coloneqq0\)).
\end{proposition}
\begin{proof}
Since \(1+\iota^2=0\), the form \(J\oplus J\) vanishes on \(\mathcal G\).
Its Weyls therefore represent the additive group \(\F_p^m\), with character
projections
\[
 \rho_a\coloneqq p^{-m}\sum_{v\in\F_p^m}e_p(a\cdot v)\,W_{(v,\iota v)}
 \qquad(a\in\F_p^m).
\]
Character orthogonality makes these orthogonal projections, and Weyl trace
orthogonality gives \(\Tr\rho_a=1\) and
\(|\Tr(\rho_0W_x)|=\mathbf1_{\{x\in\mathcal G\}}\).
The moment follows by summing \((\alpha')^{2\wt v}\) over \(v\).

Conjugation by \(V_y\otimes V_{y'}\) sends \(\rho_a\) to \(\rho_{a+y+\iota y'}\).
The conjugate displacements act by the same translation on the labels of
\(\rho_a^*\). Thus for either channel the uniform orbit has two-use Holevo
information \(m\log p-H(y+\iota y'\mid\mathrm{flags})\), where \(y,y'\) are
its two noise draws. For \(\mathcal P\), the effective noise is zero on
\(T_1\cap T_2\) and independently uniform elsewhere, giving \(m\lambda^2\log p\) bits.

For \(\mathcal Q\), condition on the two multiplier flags \(A_i,A_i'\) at
coordinate \(i\). The symbol \(s\) has probability \(\nu_s/k^2\) with
\(\nu_s=|I_k\cap(A_i^{-1}s-\iota A_i^{-1}A_i'I_k)|\).
For uniform \(s\in\F_p\) independent of the multipliers, the pair
\((A_i^{-1}s,-\iota A_i^{-1}A_i')\) has the law of \((Y,A)\). Hence the mean
entropy deficit on one coordinate is
\(\log(p/k^2)+k^{-2}\mathbb E_{A_i,A_i'}\sum_s\nu_s\log\nu_s
=\log(p/k^2)+(p/k^2)\mathbb E(\nu\log\nu)\).
The \(m\) coordinates are independent given the flags. Dividing the two-use
rates by \(2m\) gives both bounds.
\end{proof}

For \(p\equiv1\pmod4\) and an admissible form of sufficiently large dimension,
Theorem~\ref{thm:quant} and Proposition~\ref{prop:pair} sandwich the mask
capacity as
\[
 \frac{\lambda^2\log p}{2}\le\frac{C(\mathcal P)}{m}\le R_{\mathcal P}-\delta_p.
\]
As \(p\to\infty\), the pair-state lower bound is asymptotic to
\(\tfrac18\log p\), whereas the collision bound \(R_{\mathcal P}\) is asymptotic
to \(\tfrac14\log p\).

\paragraph{Why standard symplectic coordinates fail.}
Finally, suppose \(m/2\) of the coordinate axes span a \emph{Lagrangian} (an
isotropic subspace of dimension \(m/2\)), as occurs when the noise coordinates
are the standard symplectic pairs. A joint
eigenstate of the commuting Weyl operators along those axes achieves one-use
expected mask deficit \(\tfrac12 m\lambda\log p\) by the same character calculation. Meanwhile, for \(\mathcal Q\), every flag-conditioned output of a pure
input has rank at most \(k^m\), so its Weyl orbit achieves one-use Holevo
information at least \(m\log(\sqrt p/k)\). Subtracting the Bell rate
\(m\lambda\log(p/k)\) from the sum of these two one-use lower bounds leaves
\(m(1-\lambda)\log(\sqrt p/k)\ge0\) (since \(k\le\sqrt p\)). Thus, whenever
\(m/2\) coordinate axes mutually commute, the Bell ensemble of
Proposition~\ref{prop:bell} cannot witness a capacity separation.

\section{A deterministic channel pair}\label{sec:catalogue}

The Bell rate is the same for every nonsingular form. By using each
form of a smaller width equally often, we turn the failure probability of a
uniformly sampled nonsingular form into the exact fraction of failing
blocks in a complete list. A sender can still entangle inputs from
different blocks. We therefore bound the information carried by all
passing blocks jointly before accounting for the exceptional coordinates.
We use \(R_{\mathcal P}+R_{\mathcal Q}=\lambda\log(p/k)\),
\(1/2\le\lambda\le0.5001\) and \(1+(p-1)\alpha^2<2.03\).

\subsection{The matrix}
Let $\mathcal J_b$ be the set of nonsingular alternating $b\times b$ matrices over $\F_p$,
ordered by the indexing rule below. One complete list occupies
\(\operatorname{len}(b)\coloneqq b|\mathcal J_b|\) coordinates.
Choose the largest positive even \(b\) with \(\operatorname{len}(b)\le\sqrt m\). Place $\lfloor
m/\operatorname{len}(b)\rfloor$ complete lists on the diagonal of $J_m$, then fill the remaining coordinates in pairs
with $\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)$. If no $b$ qualifies, use only these
two-dimensional blocks. Concatenate symplectic bases obtained by coordinate-ordered elimination in
each block. Both $(J_m^{\mathsf T})^{-1}$ and the noise laws act blockwise, so the two channels
factor across the blocks for any such choice of bases.

\begin{theorem}[Deterministic channel pair]\label{thm:catalogue}
Fix any prime $p$ with $\ln p\ge336$, let $b_*=p^2+1$, and let $m$ be any even integer at least
$\operatorname{len}(b_*)^2$. For the fixed pair defined by $J_m$, all positive integers $r,s$ satisfy
\[
 \frac{\chi(\mathcal P^{\otimes r})}{r}+\frac{\chi(\mathcal Q^{\otimes s})}{s}
 +\frac{m}{2p}
 \ \le\ m\lambda\log(p/k)\ \le\ \chi(\mathcal P\otimes\mathcal Q).
\]
The Bell encoding and measurement attain the middle rate in one joint use.
Consequently the same gap holds over $C(\mathcal P)+C(\mathcal Q)$, with each capacity regularized
separately. The input and full output qubit counts are respectively $m\log p$ and $m\log[2p(p-1)]$.
More sharply, the same assertions hold for every even \(m\ge \operatorname{len}(b_\sharp)^2\), where
\begin{equation}\label{eq:sharper-width}
 s_p=\frac{1}{\sqrt p\,(10^6\ln p)^8},\qquad
 b_\sharp=2\left\lceil\frac12\left(\frac{128\ln p}{s_p}\right)^2\right\rceil .
\end{equation}
Throughout this range the Bell rate exceeds \(C(\mathcal P)+C(\mathcal Q)\)
by at least \(ms_p/2\).
\end{theorem}

The Lean formalization verifies the \(ms_p/2\) margin for the Bell measurement
against all separate blocklengths and the \(m/(2p)\) one-shot coding margin
at the same cutoff~\cite{lean-certificate}.

\paragraph{Computing an entry.}
Set $|\mathcal J_0|=1$. Choose a nonzero vector for the first row above the diagonal and pivot on its first
nonzero coordinate. The rest of that pivot row is free, and the Schur complement on the $b-2$
nonpivot indices can be any nonsingular alternating form. Reversing elimination gives a bijection, so
$|\mathcal J_b|=(p^{b-1}-1)p^{b-2}|\mathcal J_{b-2}|$. Equivalently,
\(
 |\mathcal J_b|=p^{b(b-1)/2}\prod_{j=1}^{b/2}(1-p^{-(2j-1)}).
\)
The product lies between \(1-p/(p^2-1)\) and one.
Thus \(\log_p \operatorname{len}(b)^2=b(b-1)+2\log_p b+O(1)\).
At \(b_*=p^2+1\) this gives the scale in the Letter, whereas
\(b_\sharp=O(p(\ln p)^{18})\) gives \(\log_p \operatorname{len}(b_\sharp)^2=O(p^2(\ln p)^{36})\).
To unrank an index $i\in\{0,\ldots,|\mathcal J_b|-1\}$ write
\[
 i=a+(p^{b-1}-1)(c+p^{b-2}d),\qquad
 0\le a<p^{b-1}-1,\quad 0\le c<p^{b-2}.
\]
The $b-1$ base-$p$ digits of $a+1$ give the first row beyond the diagonal. The $b-2$ digits of $c$
give the free row, and $d$ indexes the Schur complement recursively. Read digits least significant
first and index both the free row and the Schur complement by the nonpivot coordinates in increasing
order. Since \(\operatorname{len}(b)^2\le m\), the catalogue length estimate gives
\(b=O_p(1+\sqrt{\log m})\). An entry requires at most one block unranking,
so the index arithmetic and field elimination take polynomial time in
\(\log(m+1)\) at fixed \(p\).

\subsection{A finite entropy shortfall for different blocks}
Call a nonsingular form of width \(b\) good if it satisfies the bounds on mean nullity
and on the row answers from Sec.~\ref{sec:moment} and the norm test
\begin{equation}\label{eq:catalogue-norm}
 \|B_\alpha\|\le p^{4\sqrt b}[1+(p-1)\alpha^2]^{b/2}.
\end{equation}
Consider \(n\ge1\) nonsingular forms of width \(b\) satisfying the mean-nullity and
row bounds. Write \(h(\mu)\) and \(F_T\) for their joint input as in
Sec.~\ref{sec:converse}, with \(bn\) coordinates. Let \(\Delta_{\rm mom}\ge0\) be a moment overhead such that
\(\mathbb E_{P_\alpha}F_T\le2^{bn(R_{\mathcal Q}+\Delta_{\rm mom})}\)
for every joint input. For good blocks take
\(\Delta_{\rm mom}=4\log p/\sqrt b\), because the norms in
\eqref{eq:catalogue-norm} multiply. For \(n\) copies of any admissible
form, \eqref{eq:radial} instead gives \(\Delta_{\rm mom}=2b^{-1/8}\).

\begin{lemma}[Entropy shortfall for different blocks]\label{lem:heterogeneous}
Under this moment estimate, for every even
\(b\ge b_\sharp\) and every joint input,
\(h(\lambda)\le R_{\mathcal P}+\Delta_{\rm mom}-s_p\).
The Holevo informations of the mask- and dilation-channel products are at
most \(bn(R_{\mathcal P}+\Delta_{\rm mom}-s_p)\) and
\(bn(R_{\mathcal Q}+\Delta_{\rm mom})\), respectively.
\end{lemma}
\begin{proof}
The change of measure and the conjugate-input calculation in
Proposition~\ref{prop:separate} give the tilt, contact and dilation
bounds with overhead \(\Delta_{\rm mom}\). Suppose
\(0\le\eta_{\rm sat}=R_{\mathcal P}+\Delta_{\rm mom}-h(\lambda)\le s_p\).
We derive incompatible bounds on the information in the auxiliary register.

\paragraph{Accuracy of a local test.}
The step \(\eta\) must control two errors. The secant bound contains
\(s_p/\eta\), while the denominator in the collision bound involves
\(k\eta\). Take \(\tau_p=(10^6\ln p)^{-4}\) and \(\eta=\tau_p/\sqrt p\).
Then \(s_p/\eta=\tau_p\) and \(k\eta\le\tau_p\), so one choice works for both.
By \eqref{eq:finite-slope} the slope loss is at most
\(2.92\eta+s_p/\eta\le2\tau_p\), so the mean omitted-site divergence
\(h'(\lambda)\) is at least \(\log(p/k)-2\tau_p\) by \eqref{eq:slope}.

In \eqref{eq:finite-tilt} use \(-\ln(1-\eta)\le\eta/(1-\eta)\) and
\(\ln(1+y)\ge y/(1+y)\) to obtain
\[
 \mathbb E_{\rm o}(kG_i/p)
 \le\left(\frac{1}{1-\eta}+\frac{\tau_p\ln2}{1-\lambda}\right)
       [1+\bigl(k+(1-\lambda)/\lambda\bigr)\eta]
 \le(1+4\tau_p)(1+2\tau_p)\le1+7\tau_p .
\]
Here \(0.4999\le1-\lambda\le1/2\), \(k\le\sqrt p\) and \(\eta\le\tau_p\).

Now \eqref{eq:eigenpair} gives \(\mathbb E\phi(\xi)\le(7+2\ln2)\tau_p/2<5\tau_p\).
At bin width \(\omega=4/(10^6\ln p)\) we have \(25\mathbb E\phi(\xi)\le
125\tau_p\le\omega^4\). By \eqref{eq:finite-bin}, the mean local rejection
on an omitted site is at most \(1-2^{-\omega}(1-\omega)^2\le3\omega\).

\paragraph{Word entropy and translated tests.}
Take \(t=15/\ln p\) and \(\theta=(1-\lambda)t\).
Core completion adds at most \(b^{-1/2}\) of the sites in expectation
by \eqref{eq:completion-mean}. The mean query fraction is at least
\((1-t)(1-\lambda-b^{-1/2})>0.47\). Since the queries are omitted sites and
their local rejection agrees on the original and enlarged states,
\(\mathbb E_{\rm q}\delta_i\le 3(1-\lambda)\omega/0.47<13/(10^6\ln p)\).

The finite estimates \eqref{eq:secant}, \eqref{eq:finite-gain},
\eqref{eq:finite-query-d} and \eqref{eq:word-entropy} give
\[
\begin{aligned}
 \frac{\mathbb E H(X)}{bn}
 &\ge\theta[\log(p/k)-2\tau_p]-(\log p)/\sqrt b>5.40,\\
 \mathbb E_{\rm q}D(\gamma'_i\Vert\sigma')-\log(p/k)
 &\le\frac{11.68\theta^2+s_p+2\theta\tau_p+
       [\log p+t\log(p/k)]/\sqrt b}{\theta-t/\sqrt b}<6t .
\end{aligned}
\]
For the first bound, \(\theta\log(p/k)\ge0.4999\cdot15/(2\ln2)>5.409\).
For the second, \(\lambda+2\theta<0.55\), so
\(\operatorname{kl}(\lambda+2\theta\Vert\lambda)\le2.92(2\theta)^2\).
The denominator exceeds \(0.499t\), and \(11.68\theta^2\le2.92t^2\).
The remaining numerator terms sum to less than \(0.01t^2\), since
\(\tau_p\le(\ln p)^{-4}\), \(b^{-1/2},s_p\le p^{-1/2}\le(\ln p)^{-20}\) and
\(\ln p\ge336\).

Apply \eqref{eq:finite-shift} with \(c=p\). Using \(1-e^{-z}\le z\),
\(\ln(1+p)\le\ln p+1\) and \(k\ge0.999\sqrt p\), we obtain
\[
 \mathbb E_{\rm q}\varepsilon_i
 \le 1-2^{-6t}+2\ln(1+p)\mathbb E_{\rm q}\delta_i+\frac{1+2p}{pk}
 \le 1-2^{-6t}+\frac{27}{10^6}+\frac5{\sqrt p}.
\]

\paragraph{Two bounds on one register.}
Since the mean query fraction is at most \(1/2\) and
\(\log(p/k)\le0.501\log p\), the row-error term in
\eqref{eq:record-lower} is at most
\[
 \frac{1.07\cdot0.501\cdot15}{2\ln2}
 \left(1-2^{-6t}+\frac{27}{10^6}+\frac5{\sqrt p}\right)<0.985 .
\]
The expression decreases with \(\ln p\), so it suffices to evaluate it at
\(\ln p=336\). The two losses in the brackets of \eqref{eq:record-lower} obey
\[
 \Delta_{\rm irr}(b)\log p<0.001,\qquad
 \frac{\log(1+b\log p)+\log N_p+\log p}{b}
 \le\frac{\sqrt b+303p}{b}<0.001 .
\]
The first bound follows by substituting \(b^{-1/2}\le(\ln p)^{-20}\) and
\(t=15/\ln p\) into \(\Delta_{\rm irr}(b)\). The second uses \(b\ge p(\ln p)^{18}\),
\(\log b\le\sqrt b\) and \(\log N_p\le300p\).
Applying the row-query bound block by block, even when the forms differ, gives
\(\mathbb E I(X:Z)/(bn)>0.424(5.40-0.002)-0.985>1.30\).
For the same masks and input, \eqref{eq:record-upper} and \eqref{eq:memory}
give \(\mathbb E I(X:Z)/(bn)\le\log(2.03)+(\log p)/\sqrt b+2s_p<1.03\),
where \eqref{eq:memory} drops the nonpositive term \(-2\Delta_{\rm mom}\).
This contradicts \(\eta_{\rm sat}\le s_p\) for every \(n\). Weyl covariance
turns the mask entropy deficit into the asserted Holevo bound.
\end{proof}

For a single admissible form of size \(m\ge b_\sharp\), the lemma with
\(\Delta_{\rm mom}=2m^{-1/8}\) gives \(h(\lambda)\le R_{\mathcal P}+2m^{-1/8}-s_p\)
at every blocklength. For even \(m\ge p^{16}\), the width comparison below gives
\(m\ge p^2+1\ge b_\sharp\). Since \(s_p\ge2/p\) and \(2m^{-1/8}\le 2/p^2\le1/(4p)\),
the mask shortfall is at least \(\delta_p=1/(2p)\) and the dilation overhead is
at most \(\delta_p/2\), as required in Theorem~\ref{thm:quant}.

\subsection{Counting the exceptions and taking capacities}
Among nonsingular forms of even width \(b\ge b_\sharp\), at most \(8/\sqrt b\)
fail a test. For the norm test take \(\kappa=\lfloor\sqrt b\rfloor\) and
\(\tau_{\rm tail}=p^{4\sqrt b}\) in \eqref{eq:moment-tail}. The exponent of \(p\) is
\(4(\kappa-\sqrt b)^2-3b\le 4-3b\le-b\), so the unconditioned probability
of a nonsingular form failing \eqref{eq:catalogue-norm} is at most \(p^{-b}\).
The failure probabilities for the nullity and row bounds are at most \(2/\sqrt b\)
and \(4^be^{-pb/8}\le e^{-10b}\) by Sec.~\ref{sec:moment} and
Lemma~\ref{lem:list}. Conditioning on nonsingularity costs a factor
of at most two, giving the claimed fraction.

For even \(m\ge \operatorname{len}(b_\sharp)^2\), the catalogue rule selects \(b\ge b_\sharp\).
A complete list contains the exact fraction of failing forms, and the
padding uses fewer than \(\operatorname{len}(b)\le\sqrt m\) coordinates. The number
\(m_{\rm exc}\) of exceptional coordinates thus satisfies
\(m_{\rm exc}/m\le 8/\sqrt b+1/\sqrt m\le9/\sqrt b\). For an ensemble labeled by $X$,
send the good inputs first, keeping the exceptional input register $Q_{\rm in}$.
Write $Y_{\rm good}$ and $Y_{\rm exc}$ for the respective outputs. Data processing
and the dimension bound on conditional mutual information give
\[
 I(X:Y_{\rm good}Y_{\rm exc})\le I(X:Y_{\rm good}Q_{\rm in})
 \le I(X:Y_{\rm good})+2\log\dim Q_{\rm in}.
\]
The good output depends only on the good input marginal, even when the inputs
are entangled. For $r$ uses of either channel, $\dim Q_{\rm in}=p^{r m_{\rm exc}/2}$,
so the exceptional inputs add at most $m_{\rm exc}\log p$ to its normalized rate.

Apply Lemma~\ref{lem:heterogeneous} to the good blocks over $r$ uses of $\mathcal P$
and $s$ uses of $\mathcal Q$, with moment overhead \(\Delta_{\rm mom}=4\log p/\sqrt b\).
The good coordinates contribute at most
$(m-m_{\rm exc})(\lambda\log(p/k)+2\Delta_{\rm mom}-s_p)$ to the sum of the rates,
and the exceptional coordinates add at most \(2m_{\rm exc}\log p\).
Subtracting from the Bell rate and using \(s_p\le\log p\), the gap per coordinate is at least
\[
 s_p-2\Delta_{\rm mom}-\frac{m_{\rm exc}}m(s_p+2\log p)
 \ \ge\ s_p-\frac{35\log p}{\sqrt b}
 \ \ge\ \frac{s_p}{2}.
\]
The last step follows from \(\sqrt b\ge128\ln p/s_p\) and \(35/(128\ln2)<1/2\).
To compare the two sufficient widths, observe that
\(128(\ln p)(10^6\ln p)^8\le\sqrt p\).
At \(\ln p=336\) the logarithm of the left side is less than
\(167.74<336/2\), and its derivative with respect to \(\ln p\) is \(9/\ln p<1/2\)
thereafter.
Equivalently, \(s_p\ge128\ln p/p\). This gives both \(s_p\ge2/p\)
and \(b_\sharp\le p^2+1\) by \eqref{eq:sharper-width}.
This proves both thresholds in Theorem~\ref{thm:catalogue} for all \(r,s\ge1\).
The catalogue rule and thus the channel pair at each fixed size are the same
for both thresholds.

\subsection{A classical code for one joint use}\label{sec:one-shot}

\begin{proof}[Proof of Corollary~\ref{cor:one-shot}]
Take \(j=\lfloor[m\lambda\log(p/k)-m/(4p)]/\log p\rfloor\).
Encode \(u\in\F_p^j\) as the Bell label \(\mathsf G u\) for a matrix
\(\mathsf G\in\F_p^{m\times j}\). Decode to the unique message compatible
with the Bell outcome and flags, declaring an erasure on a tie. A tie
occurs if \(y-z-\mathsf G\Delta u\) is compatible with the flags for some
\(\Delta u\ne0\). This event is the same for every transmitted message.

Choose \(\mathsf G\) uniformly. Each nonzero \(\Delta u\) has a uniform
image, and compatible errors occupy a fraction \((k/p)^{|T|}\) of the
label space (Proposition~\ref{prop:bell}). The union bound over competitors
is at most \(p^j(k/p)^{|T|}\), conditional on the flags and noise.
This is at most \(2^{-m/(8p)}\) when
\(|T|\ge m(\lambda-1/[8p\log(p/k)])\).
Hoeffding's inequality for the binomial mask size bounds the probability
of the other masks. Averaging over \(\mathsf G\) thus gives a fixed code
with maximal error at most
\[
 \exp\!\left[-\frac{m}{32p^2(\log(p/k))^2}\right]+2^{-m/(8p)} .
\]
At fixed \(p\) this vanishes exponentially in \(m\). By
Theorem~\ref{thm:catalogue}, the Bell rate exceeds the separate capacities
by at least \(ms_p/2\ge m/p\). The code gives up at most
\(m/(4p)+\log p\le m/(2p)\) of that margin, since
\(m\ge \operatorname{len}(b_\sharp)^2\ge b_\sharp^2\) and \(b_\sharp\ge p(\ln p)^{18}\).
\end{proof}


\begin{thebibliography}{99}
\bibitem{holevo}
A. S. Holevo,
\href{https://doi.org/10.1109/18.651037}{The capacity of the quantum channel with general signal states},
\emph{IEEE Trans. Inf. Theory} \textbf{44}, 269--273 (1998).
\bibitem{hsw}
B. Schumacher and M. D. Westmoreland,
\href{https://doi.org/10.1103/PhysRevA.56.131}{Sending classical information via noisy quantum channels},
\emph{Phys. Rev. A} \textbf{56}, 131--138 (1997).
\bibitem{bennett-divincenzo-smolin}
C. H. Bennett, D. P. DiVincenzo, and J. A. Smolin,
\href{https://doi.org/10.1103/PhysRevLett.78.3217}{Capacities of quantum erasure channels},
\emph{Phys. Rev. Lett.} \textbf{78}, 3217--3220 (1997).
\bibitem{king-depolarizing}
C. King,
\href{https://doi.org/10.1109/TIT.2002.806153}{The capacity of the quantum depolarizing channel},
\emph{IEEE Trans. Inf. Theory} \textbf{49}, 221--229 (2003).
\bibitem{shor-entanglement-breaking}
P. W. Shor,
\href{https://doi.org/10.1063/1.1498000}{Additivity of the classical capacity of entanglement-breaking quantum channels},
\emph{J. Math. Phys.} \textbf{43}, 4334--4340 (2002).
\bibitem{king-unital}
C. King,
\href{https://arxiv.org/abs/quant-ph/0103156}{Additivity for unital qubit channels},
\emph{J. Math. Phys.} \textbf{43}, 4641--4653 (2002).
\bibitem{king-hadamard}
C. King, K. Matsumoto, M. Nathanson, and M. B. Ruskai,
\href{https://math-mprf.org/journal/articles/id1123/}{Properties of conjugate channels with applications to additivity and multiplicativity},
\emph{Markov Process. Relat. Fields} \textbf{13}, 391--423 (2007).
\bibitem{gaussian-optical}
V. Giovannetti, R. Garc\'ia-Patr\'on, N. J. Cerf, and A. S. Holevo,
\href{https://doi.org/10.1038/nphoton.2014.216}{Ultimate classical communication rates of quantum optical channels},
\emph{Nat. Photonics} \textbf{8}, 796--800 (2014).
\bibitem{gaussian-optimizer}
V. Giovannetti, A. S. Holevo, and R. Garc\'ia-Patr\'on,
\href{https://arxiv.org/abs/1312.2251}{A solution of Gaussian optimizer conjecture for quantum channels},
\emph{Commun. Math. Phys.} \textbf{334}, 1553--1571 (2015).
\bibitem{tang-damping}
Z. Tang, C. Zhu, G. Bai, and X. Wang,
\href{https://arxiv.org/abs/2609.28592}{Classical capacity and entanglement cost of the amplitude damping channel},
arXiv:2609.28592 (2026).
\bibitem{fang-damping}
K. Fang,
\href{https://arxiv.org/abs/2609.14621}{The classical capacity of generalized amplitude-damping channels and its strong-converse exponent},
arXiv:2609.14621 (2026).
\bibitem{openai-damping}
OpenAI,
\href{https://github.com/openai/math/blob/adc7f1241b42e322a6451854ab7e4b4c146bf78a/preprints/Classical-capacity-and-entropy-inequalities-for-generalized-amplitude-damping-September-24-2026/paper.pdf}{Classical capacity and entropy inequalities for generalized amplitude damping}, Theorem~1.1 (2026).
\bibitem{kitamura-qubit}
K. Kitamura,
\href{https://github.com/KitaKen1/qubit-strong-additivity}{Strong Holevo additivity for qubit channels} (2026).
\bibitem{wu-phase}
P. Wu,
\href{https://arxiv.org/abs/2610.40585}{Classical communication over quantum channels: Does entanglement help in nature?},
arXiv:2610.40585 (2026).
\bibitem{hastings}
M. B. Hastings,
\href{https://doi.org/10.1038/nphys1224}{Superadditivity of communication capacity using entangled inputs},
\emph{Nat. Phys.} \textbf{5}, 255--257 (2009).
\bibitem{wang}
J. Wang,
\href{https://arxiv.org/abs/2609.18222v2}{Unbounded Holevo additivity gaps in finite dimensions},
arXiv:2609.18222v2 [quant-ph] (2026).
\bibitem{cheng-lovitz-wu}
H.-C. Cheng, B. Lovitz, and P. Wu,
\href{https://arxiv.org/abs/2609.26743v2}{Explicit channels with unbounded gains in classical communication using entangled inputs},
arXiv:2609.26743v2 [quant-ph] (2026).
\bibitem{shou-gorshkov}
L. Shou and A. V. Gorshkov,
\href{https://arxiv.org/abs/2609.23946v2}{A constructive violation of additivity of minimum output von Neumann entropy},
arXiv:2609.23946v2 [quant-ph] (2026).
\bibitem{lovitz-wu}
B. Lovitz and P. Wu,
\href{https://arxiv.org/abs/2608.25961v2}{Superadditivity of classical communication over quantum channels via random and deterministic permutations},
arXiv:2608.25961v2 [quant-ph] (2026).
\bibitem{collins-youn}
B. Collins and S.-G. Youn,
\href{https://doi.org/10.4171/DM/898}{Additivity violation of the regularized minimum output entropy},
\emph{Doc. Math.} \textbf{27}, 1299--1320 (2022).
\bibitem{kalantar-shobeiri}
M. Kalantar and H. Shobeiri,
\href{https://doi.org/10.1090/proc/17524}{More examples of additivity violation of the regularized minimum output entropy in the commuting-operator setup},
\emph{Proc. Amer. Math. Soc.}, published online November 23, 2026.
\bibitem{note-commuting}
Whether this violation implies superadditivity of regularized \(\chi\) in the
commuting-operator setup remains open; see Ref.~\cite{collins-youn}, Sec.~5,
remark~(4).
\bibitem{klw-one-shot}
S. Khatri, L. Lami, and M. M. Wilde,
\href{https://www.markwilde.com/PQCT-khatri-wilde.pdf}{\emph{Principles of Quantum Communication Theory: A Modern Approach}} (2025).
\bibitem{werner-dense}
R. F. Werner,
\href{https://doi.org/10.1088/0305-4470/34/35/332}{All teleportation and dense coding schemes},
\emph{J. Phys. A: Math. Gen.} \textbf{34}, 7081--7094 (2001).
\bibitem{fukuda-king-moser}
M. Fukuda, C. King, and D. Moser,
\href{https://arxiv.org/abs/0905.3697}{Comments on Hastings' additivity counterexamples},
\emph{Commun. Math. Phys.} \textbf{296}, 111--143 (2010).
\bibitem{collins-fukuda-nechita}
B. Collins, M. Fukuda, and I. Nechita,
\href{https://doi.org/10.1142/S2010326312500189}{Low entropy output states for products of random unitary channels},
\emph{Random Matrices Theory Appl.} \textbf{2}, 1250018 (2013).
\bibitem{collins-haagerup}
B. Collins,
\href{https://arxiv.org/abs/1603.00577}{Haagerup's inequality and additivity violation of the minimum output entropy},
\emph{Houston J. Math.} \textbf{44}, 253--261 (2018).
\bibitem{shor}
P. W. Shor,
\href{https://doi.org/10.1007/s00220-003-0981-7}{Equivalence of additivity questions in quantum information theory},
\emph{Commun. Math. Phys.} \textbf{246}, 453--472 (2004).
\bibitem{holevo-covariance}
A. S. Holevo,
\href{https://doi.org/10.4171/022-3/49}{The additivity problem in quantum information theory},
in \emph{Proceedings of the International Congress of Mathematicians, Madrid 2006},
Vol.~III, pp.~999--1018.
\bibitem{sm}
See the \hyperref[supplement]{appended SM} for the all-blocklength moment and
entropy estimates, the probabilistic construction, and the deterministic
channel pair with an explicit capacity gap. For the entropy definitions and
operator inequalities used there, see~\cite{petz,mdsft,wwy,jensen,araki}.
\bibitem{note-css}
Such products represent qudit
Pauli errors in stabilizer codes~\cite[Sec.~2]{gottesman-qudits}. In
Calderbank--Shor--Steane codes, the generators can be chosen as pure shifts
or pure phases. A shift with exponents \(s\) and a phase with exponents \(t\)
commute exactly when \(s\cdot t=0\) in \(\F_p\)~\cite{ketkar}.
\bibitem{gottesman-qudits}
D. Gottesman,
\href{https://arxiv.org/abs/quant-ph/9802007}{Fault-tolerant quantum computation with higher-dimensional systems},
\emph{Chaos Solitons Fractals} \textbf{10}, 1749--1758 (1999).
\bibitem{ketkar}
A. Ketkar, A. Klappenecker, S. Kumar, and P. K. Sarvepalli,
\href{https://arxiv.org/abs/quant-ph/0508070}{Nonbinary stabilizer codes over finite fields},
\emph{IEEE Trans. Inf. Theory} \textbf{52}, 4892--4914 (2006).
\bibitem{hayden-winter}
P. Hayden and A. Winter,
\href{https://doi.org/10.1007/s00220-008-0624-0}{Counterexamples to the maximal \(p\)-norm multiplicativity conjecture for all \(p>1\)},
\emph{Commun. Math. Phys.} \textbf{284}, 263--280 (2008).
\bibitem{lindblad}
G. Lindblad,
\href{https://doi.org/10.1007/BF01609396}{Completely positive maps and entropy inequalities},
\emph{Commun. Math. Phys.} \textbf{40}, 147--151 (1975).
\bibitem{lean-certificate}
J. Wang,
\href{https://github.com/JWang226/Non-additivity-of-Classical-Capacities}{Nonadditivity of the unassisted classical capacity of quantum channels},
GitHub repository (2026).
\bibitem{petz}
D. Petz,
Quasi-entropies for finite quantum systems,
\emph{Rep. Math. Phys.} \textbf{23}, 57--65 (1986).
\bibitem{mdsft}
M. M\"uller-Lennert, F. Dupuis, O. Szehr, S. Fehr, and M. Tomamichel,
On quantum R\'enyi entropies: a new generalization and some properties,
\emph{J. Math. Phys.} \textbf{54}, 122203 (2013).
\bibitem{wwy}
M. M. Wilde, A. Winter, and D. Yang,
\href{https://arxiv.org/abs/1306.1586}{Strong converse for the classical capacity of entanglement-breaking and Hadamard channels via a sandwiched R\'enyi relative entropy},
\emph{Commun. Math. Phys.} \textbf{331}, 593--622 (2014).
\bibitem{jensen}
F. Hansen and G. K. Pedersen,
\href{https://doi.org/10.1112/S0024609303002200}{Jensen's operator inequality},
\emph{Bull. London Math. Soc.} \textbf{35}, 553--564 (2003).
\bibitem{araki}
H. Araki,
\href{https://doi.org/10.1007/BF01045887}{On an inequality of Lieb and Thirring},
\emph{Lett. Math. Phys.} \textbf{19}, 167--170 (1990).
\end{thebibliography}
\end{document}